\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\DeclareFieldFormat{title}{\iffieldundef{url}{\mkbibemph{#1}}{\href{\thefield{url}}{\mkbibemph{#1}}}}

\newcommand{\rev}{9fd333f97c07032e6c22c599b19ef0bad31086484c9daa5c828e4461d31f78f2}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\ev}[1]{\mathbf e_{#1}}
\newcommand{\Ent}[1]{H(#1)}
\newcommand{\CEnt}[2]{H(#1\mid #2)}
\newcommand{\MI}[2]{I(#1;#2)}
\newcommand{\CMI}[3]{I(#1;#2\mid #3)}
\newcommand{\Pal}{\mathcal P}
\newcommand{\Pz}{P_0}
\newcommand{\Pp}{P_+}
\newcommand{\Dlaw}{\mathcal D}
\newcommand{\rp}[1]{r_{#1}}
\newcommand{\RS}[1]{G_{#1}}
\newcommand{\RSa}[1]{\bar G_{#1}}
\newcommand{\RSd}[2]{G_{#1}^{#2}}
\newcommand{\RSad}[2]{\bar G_{#1}^{#2}}
\newcommand{\RSLR}[2]{G_{#1,#2}}
\newcommand{\fs}{f}
\DeclareMathOperator{\supp}{supp}
\newcommand{\cp}[2]{p_{#1\mid #2}}

\title{Ingleton stability and induced matchings of linear size: a converse for palette parity laws}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Ingleton stability and induced matchings of linear size: a converse for palette parity laws}

\hypersetup{
  pdftitle={Ingleton stability and induced matchings of linear size: a converse for palette parity laws},
  pdfauthor={Yifeng Li},
  pdfsubject={We study the sharpness of the O(epsilon log(1/epsilon)) stability bound for the Ingleton inequality under four approximate conditional independence constraints. We introduce palette parity laws, in which a random colour specifies a bit flip of an independent uniform mask and two endpoint observations reveal complementary coordinates and palette parities. We prove that these laws attain the stability bound in order at every sufficiently small error level if and only if, for some alpha, delta > 0 and every sufficiently large N, a bipartite graph on N+N vertices decomposes into at least N\textasciicircum(1/2+delta) induced matchings of size at least alpha N. The characterisation also holds with numerical padding or an average matching size requirement. The existence of such graphs remains open. For general finite laws with bounded errors, a deficit growing linearly in a parameter R, and additional conditional entropy and support bounds, we obtain polynomially many induced matchings of linear size on graphs with exp(O(R)) vertices. The proofs use weighted sampling and, for general laws, a posterior likelihood comparison. The results are formalised in Lean 4.},
  pdfkeywords={Ingleton inequality, entropy region, Ruzsa--Szemer\'edi graphs, induced matchings, information inequalities, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
We study the sharpness of the $O(\varepsilon\log(1/\varepsilon))$ stability bound for the Ingleton
inequality under four approximate conditional independence constraints. We introduce palette
parity laws, in which a random colour specifies a bit flip of an independent uniform mask and two
endpoint observations reveal complementary coordinates and palette parities. We prove that these
laws attain the stability bound in order at every sufficiently small error level if and only if,
for some $\alpha,\delta>0$ and every sufficiently large $N$, a bipartite graph on $N+N$ vertices
decomposes into at least $N^{1/2+\delta}$ induced matchings of size at least $\alpha N$. The
characterisation also holds with numerical padding or an average matching size requirement. The
existence of such graphs remains open. For general finite laws with bounded errors, a deficit
growing linearly in a parameter $R$, and additional conditional entropy and support bounds, we
obtain polynomially many induced matchings of linear size on graphs with $\exp(O(R))$ vertices.
The proofs use weighted sampling and, for general laws, a posterior likelihood comparison. The
results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

For finite random variables $U,V,A,B$ write $J=\MI UV$ and
\[
\Delta=\MI UV-\CMI UVA-\CMI UVB-\MI AB
\]
for the Ingleton deficit, so that the Ingleton inequality reads $\Delta\le0$, and call
$e_1=\CMI UAV$, $e_2=\CMI VAU$, $e_3=\CMI UBV$, $e_4=\CMI VBU$ the four errors
(\cref{sec:defs-notation}); logarithms are natural. Matveev and Romashchenko proved that if the four
errors are at most $\varepsilon J$, then $\Delta\le O(\varepsilon\log(1/\varepsilon))J$
\cite[Theorem~C, p.~5]{MatveevRomashchenko2026}, and they wrote that they do not know whether
this error term is asymptotically tight \cite[Remark~3, pp.~5--6]{MatveevRomashchenko2026}. We
investigate whether the upper bound can be attained in order, and derive graph-theoretic conditions
equivalent to such attainment for palette parity laws. Fox, Huang and Sudakov call a graph an
$(r,t)$-RS graph if its edge set is partitioned into $t$ induced matchings of size $r$, and ask for
which $r$ and $t$ an $(r,t)$-RS graph on $n$ vertices exists
\cite[Problem~1.1, p.~1]{FoxHuangSudakov2017}. For matchings of linear size they describe
$(cn,n^{\Omega(1/\log\log n)})$-RS graphs for every positive constant $c<1/4$
\cite[p.~2]{FoxHuangSudakov2017}; their $n$ counts all vertices. The graphs of this paper are
bipartite with $N$ vertices on each side, so that $n=2N$.

The laws we consider are built from a colour and a uniform mask of bits, in the way a uniformly
random edge of a graph whose edges are coloured by induced matchings selects the bit to be
flipped (\cref{lem:one-graph}). A \emph{palette parity law} (\cref{def:palette}) consists of
random variables $X$, $Y$ and $Z\in\nset d$ on a finite probability space, sets
$P_x,Q_y\subseteq\nset d$ with $P_X\cap Q_Y=\{Z\}$ on every atom of positive probability, a vector
$U$ uniform on $\Ftwo^d$ and independent of $(X,Y,Z)$, the vector $V=U+\ev Z$, and
\[
A=\bigl(X,\rp{P_X}(U)\bigr),\qquad B=\bigl(Y,\rp{Q_Y}(U)\bigr),
\]
where $\rp F(u)$ consists of the coordinates of $u$ outside $F$ and the sum of its coordinates in
$F$ (\cref{def:restrict}). For $c,\varepsilon,\tau\in\R$, $\Pal(c,\varepsilon,\tau)$ is the
statement that some palette parity law satisfies $M=J+\tau>0$, $e_1,e_3\le\varepsilon M$ and
$\Delta\ge c\varepsilon\log(1/\varepsilon)M$; then also $e_2=e_1$ and $e_4=e_3$
(\cref{prop:palette}). We write $\Pz(c)$ if $\Pal(c,\varepsilon,0)$ holds for every sufficiently
small $\varepsilon>0$, and $\Pp(c)$ if every sufficiently small $\varepsilon>0$ admits $\tau\ge0$
with $\Pal(c,\varepsilon,\tau)$. For $N\in\N$ and $k,s\in\R$, $\RS N(k,s)$ states that some
bipartite graph with vertex set $\nset N$ on each side has its edges partitioned into at least $k$
induced matchings of at least $s$ edges each, $\RSa N(k,s)$ is the same statement with the
average size of the matchings in place of the minimum, and
$\RSd N\delta(\alpha)=\RS N(N^{1/2+\delta},\alpha N)$,
$\RSad N\delta(\alpha)=\RSa N(N^{1/2+\delta},\alpha N)$ (\cref{def:rs}).

\subsection{Main results}\label{sec:intro-results}

\begin{theorem}\label{thm:equivalence}
Consider the following assertions.
\begin{enumerate}[label=(C\arabic*)]
\item There is $c>0$ such that $\Pz(c)$ holds.
\item There is $c>0$ such that $\Pp(c)$ holds.
\item There are $\alpha,\delta\in\R$ with $\alpha>0$ and $\delta>0$ and there is $N_0\in\N$ such
that $\RSd N\delta(\alpha)$ holds for every $N\in\N$ with $N\ge N_0$.
\item There are $\alpha,\delta\in\R$ with $\alpha>0$ and $\delta>0$ and there is $N_0\in\N$ such
that $\RSad N\delta(\alpha)$ holds for every $N\in\N$ with $N\ge N_0$.
\end{enumerate}
Then (C1) and (C2) are equivalent, (C2) and (C3) are equivalent, and (C3) and (C4) are
equivalent. Moreover, let $\alpha,\delta\in\R$ with $\alpha>0$ and $\delta>0$, and suppose that
there is $N_0\in\N$ such that $\RSad N\delta(\alpha)$ holds for every $N\ge N_0$. Then $\Pz(c)$
holds for
\[
c=\frac{\delta}{3(1+2\delta)\log(2/\min(\alpha,1))} .
\]
\end{theorem}

The implication from (C2) to (C3) is the first part of the following theorem, which gives an
explicit exponent.

\begin{theorem}\label{thm:extraction}
Let $c\in\R$ with $c>0$, and put $d_c=ce^{-8/c}/256$.
\begin{enumerate}[label=(\alph*)]
\item If $\Pp(c)$ holds, then there are $\alpha>0$ and $N_0\in\N$ such that $\RSd N{d_c}(\alpha)$
holds for every $N\in\N$ with $N\ge N_0$.
\item If for every $t>0$ there are $\varepsilon$ with $0<\varepsilon<t$ and $\tau\ge0$ such that
$\Pal(c,\varepsilon,\tau)$ holds, then there is $\alpha>0$ such that for every $N_0\in\N$ there is
$N\in\N$ with $N\ge N_0$ and $\RS N\bigl(N^{1/2+2d_c},\alpha N\bigr)$.
\end{enumerate}
\end{theorem}

The witnesses in \cref{thm:extraction} may be arbitrary palette parity laws. \Cref{def:palette}
requires neither uniform endpoint and colour distributions nor coloured supports that are induced
matching decompositions, and from every witness of $\Pal(c,\varepsilon,\tau)$, \cref{prop:repeated-colour}
produces a witness of $\Pal(c,\varepsilon,\tau)$ with two atoms of positive probability that share
$X$ and $Z$, differ in $Y$ and whose triples $(X,Y,Z)$ have unequal masses, so that the colour $Z$
occurs twice at one vertex. The graphs of \cref{thm:extraction} are constructed by sampling two
lists of vertices from the law (\cref{prop:sampling}), not read off the support.

Our third theorem drops the palette structure. For $C,c,R\in\R$ let $\Dlaw(C,c,R)$ be the statement
that there are random variables $U,V,A,B$ on a finite probability space, with values in arbitrary
sets, whose four errors are at most $C$, with $\Delta\ge cR$ and $\CEnt VU\le CR$, and such that
for every value $v$ of $V$ at most $e^{CR}$ values of $U$ occur together with $v$ on atoms of
positive probability (\cref{def:general}).

\begin{theorem}\label{thm:general}
Let $C,c\in\R$ with $C>0$ and $c>0$, and put
\[
b=\frac{16(C+1)(2C+1)}c,\qquad\gamma=\frac{c^2}{512(C+1)(2C+1)} .
\]
There are $\alpha,R_0\in\R$ with $\alpha>0$ such that for every $R\in\R$ with $R\ge R_0$ the
following holds: if $\Dlaw(C,c,R)$, then $\RS N(N^\gamma,\alpha N)$ holds for $N=\cl{e^{bR}}$.
\end{theorem}

The numbers $\alpha$ and $R_0$ are chosen before $R$ and before the random variables, and the
size $N$ depends only on $C$, $c$ and $R$. Along sequences of scales this gives the following: for
$C,c>0$ and $\gamma$ as in \cref{thm:general} there is $\alpha>0$ such that, if for every
$R_0\in\R$ there is $R\ge R_0$ with $\Dlaw(C,c,R)$, then for every $N_0\in\N$ there is $N\ge N_0$
with $\RS N(N^\gamma,\alpha N)$, and such that, if there is $R_0$ with $\Dlaw(C,c,R)$ for every
$R\ge R_0$, then there is $N_0\in\N$ with $\RS N(N^\gamma,\alpha N)$ for every $N\ge N_0$. Both
follow from \cref{thm:general} with its $\alpha$ and $R_0$: in the first case an $R\ge\max(R_0,N_0/b)$
with $\Dlaw(C,c,R)$ gives $\cl{e^{bR}}\ge bR+1\ge N_0$, and in the second, for $R_1$ the larger of
the two thresholds and $N\ge\cl{e^{bR_1}}$, the scale $R=(\log N)/b\ge R_1$ gives $\cl{e^{bR}}=N$.

For every finite law and all maps $U,V,A,B$ into arbitrary sets,
\[
\Delta+e_1+e_3=\CEnt UV-\CEnt U{(A,B)}-\CMI ABU,\qquad
\Delta+e_2+e_4=\CEnt VU-\CEnt V{(A,B)}-\CMI ABV,
\]
by the definitions of \cref{sec:defs-notation} and \cref{lem:fibres}(f), and in particular
$\Delta+e_1+e_3\le\CEnt UV$ by \cref{lem:logbounds}(d), (g).

Hence, for $C,c,R\in\R$ with $R>0$, $\Dlaw(C,c,R)$ implies $c\le C$, because $\CEnt UV\le CR$
by \cref{lem:support}(a) and $e_1,e_3\ge0$ (\cref{lem:logbounds}(g)), so that
$cR\le\Delta\le CR$; if moreover $C>0$ and $c>0$, then $2c^2\le2C^2<(C+1)(2C+1)$, that is, $\gamma<1/1024$.

\Cref{thm:general} also holds with the roles of $U$ and $V$ interchanged in the last two
conditions: for $C,c>0$ there are $\alpha>0$ and $R_0$ such that for every $R\ge R_0$, if
$U,V,A,B$ on a finite probability space, with values in arbitrary sets, have four errors at most $C$, $\Delta\ge cR$,
$\CEnt UV\le CR$ and, for every value $u$ of $U$, at most $e^{CR}$ values of $V$ occurring together
with $u$ on atoms of positive probability, then $\RS N(N^\gamma,\alpha N)$ holds for
$N=\cl{e^{bR}}$. Indeed $\Delta$ is unchanged when $U$ and $V$ are interchanged and the errors are
permuted, so $(V,U,A,B)$ witnesses $\Dlaw(C,c,R)$.

\subsection{Relation to earlier work}\label{sec:intro-earlier}

\paragraph{Stability of the Ingleton inequality.}
After the statement of their Theorem~C, Matveev and Romashchenko note that tightness of the
error term would imply that neither the set of entropic vectors of four random variables nor its
closure is semialgebraic \cite[Remark~3, p.~6]{MatveevRomashchenko2026}. Takahashi proves that for
every $z>0$ some entropic vector of four random variables has positive error sum $P$ and Ingleton
deficit larger than $zP$, and that the closure of the set of entropic vectors of four random variables is not semialgebraic
\cite[\texttt{proofs/itp-entropy-region.lean}, lines 2790--2810]{Takahashi2026}. Quantitative
bounds of the stability type have different normalisations. Csirmaz proves that for every integer
$k>1$, if $\CMI UAV+\CMI VAU$ and $\CMI UBV+\CMI VBU$ are both at most $2^{-k}J$, then the Ingleton
expression in his sign convention is at least $-3k2^{-k}J$
\cite[Theorem~3]{Csirmaz2026stability}. Mergen considers the closed almost-entropic cone
with error sum equal to $\varepsilon$, normalises by joint entropy one or by principal mutual
information one, and states that the first supremum is at least
$(1/16-o(1))\varepsilon\log_2(1/\varepsilon)/\log_2\log_2(1/\varepsilon)$ and the second, which is
at least the first, is at most $\tfrac12\varepsilon\log_2(1/\varepsilon)+\varepsilon$
\cite[Theorem~1, p.~3]{Mergen2026}. For the
supremum $\omega(\varepsilon)$ of $\Delta/J$ over finite laws with $J>0$ and all four errors at
most $\varepsilon J$, Chandler proves a lower bound of order
$\varepsilon\log(1/\varepsilon)/\log\log(1/\varepsilon)$ \cite[Theorem~4, p.~3]{Chandler2026},
using induced matching families, constructed for every integer $N\ge e^{1158}$, with at most $N$
vertices on each side, at least $N^{7/10}$ colours and at least $e^{-24}(\log N)^{-7/3}N$ edges per
colour on average \cite[Theorem~27, p.~15]{Chandler2026}. Our principal result is a converse for
palette parity laws.

\paragraph{Graph laws and \cref{thm:extraction}.}
Csirmaz considers the laws of bipartite graphs with $n$ vertices on each side whose edges are
partitioned into $m$ induced matchings of equal size $\mu$, every vertex being covered by exactly
$r$ of them, computes the deficit $I$ and the error sum $C$ in bits and in the projection of his
display~(4), and observes that the rate $x/\log(1/x)$ needs $C=O(1)$ and $I\ge\eta\log r$ for a
fixed $\eta>0$, hence matchings of linear size and at least $n^{1/2+\eta/4}$ of them
\cite[Section~6, p.~11]{Csirmaz2026graphs}. In his laws a uniform edge selects the flipped bit of a
uniform vector and each endpoint reports the bits outside its incident matchings, without a parity
bit \cite[Section~5, p.~9]{Csirmaz2026graphs}.

Chandler asks whether, conversely to his Proposition~5, a lower bound of order
$\varepsilon\log(1/\varepsilon)$ for the laws of induced matching families forces families whose
number of colours is a power of $N$ with exponent above $1/2$ and whose matchings have linear
average size \cite[Remark~36, p.~21]{Chandler2026}. These laws use a uniformly random edge, its
colour and an independent uniform mask, with the readouts of the bits outside each palette and of
their parity \cite[(11) and Proposition~13, p.~7]{Chandler2026}; his colour set may contain colours
that occur on no edge \cite[Section~2, p.~6]{Chandler2026}, and he pads by appending a common
independent random variable $W$ to the four variables \cite[Lemma~24, p.~14]{Chandler2026}. With
the colour set relabelled by $\nset d$ these laws are those of \cref{cor:decomposition-law}, and by
\cref{cor:padding} the padding enters the numerical clauses of \cref{def:palette} as the number
$\tau=\Ent W$. \Cref{thm:extraction} therefore answers his Remark~36 affirmatively for the graph
construction, including common independent padding, and it applies to every palette parity law,
with $\delta=ce^{-8/c}/256$ and with every matching, not only their average, of linear size.

\paragraph{\Cref{thm:equivalence}.}
Chandler's Proposition~5 states that if $0<\alpha<1$, $\delta>0$ and every sufficiently large
integer $N$ admits a bipartite graph with at most $N$ vertices on each side whose edges are
partitioned into at least $N^{1/2+\delta}$ induced matchings of average size at least $\alpha N$,
then $\omega(\varepsilon)\ge\delta\varepsilon\log(1/\varepsilon)/(2\log(1/\alpha))$ for all
sufficiently small $\varepsilon>0$ \cite[Proposition~5, p.~3]{Chandler2026}. The implication from
(C4) to (C1) in \cref{thm:equivalence} gives unpadded palette parity laws with the constant
$\delta/(3(1+2\delta)\log(2/\min(\alpha,1)))$: we obtain them by retaining a prescribed number
of colour classes before forming the mask (\cref{prop:reverse}).
This gives a direct graph-to-law implication within the same class used in the converse, and
together with \cref{thm:extraction} it makes the four assertions of \cref{thm:equivalence}
equivalent.

\paragraph{\Cref{thm:general}.}
\Cref{thm:general} treats the question of \cref{thm:extraction} for laws without a palette, a mask
or a flipped coordinate. The errors are bounded by a constant $C$, the deficit grows linearly in
the scale $R$, and $\CEnt VU$ and the logarithms of the conditional support sizes of $U$ given $V$
are at most $CR$; the graph has $N=\cl{e^{bR}}$ vertices on each side. Of these hypotheses only
the support bound is not scaled by mixing with a constant law: by \cref{rem:dilution}, mixing with
weight $p\in(0,1]$ multiplies $\Delta$, the four errors and both conditional entropies by $p$ and
leaves the conditional supports of the mixed branch unchanged. \Cref{thm:general} has additional
scale hypotheses, and its exponent is below $1/1024$ whenever $\Dlaw(C,c,R)$ holds for some $R>0$,
as shown after its statement.

\paragraph{New results.}
The new results are the extraction theorem for arbitrary palette parity laws
(\cref{thm:extraction}), the resulting equivalence with the induced matching existence problem
(\cref{thm:equivalence}), and an extraction theorem for general laws under conditional size bounds
(\cref{thm:general}). A common weighted sampling result (\cref{prop:sampling}) converts suitable
arrays into induced matchings. The general-law argument obtains the required separation by
comparing posterior likelihoods (\cref{sec:densities-posterior}).

\subsection{Outline of the proofs}\label{sec:intro-outline}

\Cref{sec:defs} fixes the notation, defines palette parity laws and induced matching partitions,
and proves the reverse implication: \cref{prop:palette} expresses $J$, the four errors and $\Delta$
of a palette parity law through $(X,Y,Z)$, namely $J=d\log2-\Ent Z$, $e_1=e_2=\MI XZ$,
$e_3=e_4=\MI YZ$ and $\Delta=\Ent Z-\MI XZ-\MI YZ-\MI XY$; \cref{lem:one-graph} computes the
palette parity law of a uniformly random edge of an induced matching partition with an
independent uniform mask; \cref{prop:reverse} chooses the number of colours and then the size of
the graph; and \cref{sec:graphlaws-reverse} ends with the proof of \cref{thm:equivalence}.
\Cref{sec:sampling} collects the operations on induced matching decompositions and proves the
weighted sampling result, \cref{prop:sampling}, on which both extractions end: from nonnegative
arrays, one for each colour, whose row and column sums are controlled by two reference laws and
whose positive cells determine their colour by the row and by the column, it builds an induced
matching decomposition by sampling rows and columns, discarding for each colour those of large
weight and choosing a matching in the rest; one pair of sampled lists serves all colours, since
the second moments of the sampled sums are bounded before summing over colours
(\cref{lem:secondmoment}).

\paragraph{Palette extraction.}
The danger is that $Z$ is nearly constant. Using only the singleton clause,
\cref{prop:parameters}(a) bounds the mass $p$ off a largest atom of $Z$, and also $p\log(1/p)$, by
$\MI XZ+\MI YZ$, and \cref{prop:parameters}(b) turns the numerical clauses into
$\MI XZ,\MI YZ\le2/c$, $\log d$ between $2\lambda\log(1/\varepsilon)$ and
$\log(1/\varepsilon)+O(1)$, and colour entropy $\Ent Z-\MI XY\ge\lambda\log d$, with
$\lambda=ce^{-8/c}/4$. In \cref{sec:extraction}, \cref{prop:colour-entropy} restricts the law to
typical triples (\cref{lem:typical}), groups the retained colours into one bin of comparable mass
$e^{-l}$, and applies \cref{prop:sampling} with $K=e^{2(l+1)-\lambda\log d/2}$. The surplus
$\lambda\log d/2$ from the typicality condition brings $K$ below $e^{2(l+1)}$; it pays for the
number of bins and gives at least $m^{1/2+\lambda/32}$ matchings. The proof of
\cref{thm:extraction} (\cref{sec:extraction-scales}) obtains one graph size $n$ for each small
$\varepsilon$, with $\log n$ comparable to $\log(1/\varepsilon)$, and reaches every large $N$ by a
bounded power of the graph of size $n$ and copies of it, at the cost of half the gain in the
exponent.

\paragraph{General laws.}
For general laws the candidate colours are the values of $U$, and nothing separates them a priori.
\Cref{sec:densities} compares the law of $(A,B)$ given $U=u$ with the product of the two
conditional laws of $A$ and $B$ given $U=u$, weighted by the mass of $u$ (the array $q_u$), and
introduces the posterior $\sigma_{ab}(u)$ of $u$ under these products and the posterior log ratio
$P$ (\cref{def:posterior}). Its mean is at least $\Delta+e_1+e_3$ (\cref{prop:posterior}), and $P$
is at most the conditional self-information $S_{U\mid V}$. The support hypothesis enters through
\cref{lem:support}: it bounds $\CEnt UV$ by $CR$ and the tail of $S_{U\mid V}$, and so turns the
lower bound on the mean of $P$ into a lower bound on the probability that $P$ is large.
\Cref{prop:joint-typical} then gives positive mass to quadruples at which $P$ is large and the four
conditional information densities, the joint log ratio and $S_{V\mid U}$ are controlled. In
\cref{sec:selection}, \cref{prop:good-mass} fixes a value $v$ of $V$ (\cref{lem:slice}), takes the
conditional laws of $(A,B)$ given $U=u$ and $V=v$ as arrays, and bounds the weight of every
competing candidate passing the endpoint tests by $e^{-h+t+8r}\sigma_{ab}$; \cref{prop:overlap}
isolates the candidates and applies \cref{prop:sampling}. \Cref{sec:general} chooses the
parameters as multiples of $R$ (\cref{prop:finite-alphabets}) and removes the finiteness of the
value sets at the start of the proof of \cref{thm:general}.

\paragraph{Formal verification.}
The statements of this paper are formalised in Lean~4 with Mathlib: in batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0154}{\texttt{B0154}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:equivalence,thm:extraction,thm:general} are the results \texttt{R0375}, \texttt{R0374} and
\texttt{R0376}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0050/lean}{\texttt{papers/P0050/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Palette parity laws, graph laws and the reverse implication}\label{sec:defs}

This section fixes the conventions and defines the laws, information quantities, palette parity
laws, graphs and general laws that occur in \cref{thm:equivalence,thm:extraction,thm:general}; it
then computes the information quantities of palette parity laws (\cref{sec:parity-identities}) and
proves the implication from graphs to laws (\cref{sec:graphlaws-reverse}).

\subsection{Conventions}

All sets that occur as sample spaces or as sets of values, as parameters or in existential
statements, are taken from a fixed universe of sets, and existential statements about such sets
range over this universe. A sample space is a finite set; sets of values need not be finite. The
letters $N,N_0,n,d,m$ denote natural numbers, $0$ included, and $C,c,R,R_0,\alpha,\delta,\varepsilon,\tau$
denote real numbers. For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$; in particular the
coordinates of a vector in $\Ftwo^{\nset d}=\Ftwo^d$ are numbered from $0$ to $d-1$, and for
$z\in\nset d$, $\ev z\in\Ftwo^d$ is the vector with coordinate $1$ at $z$ and $0$ elsewhere.
Cardinalities of finite sets are natural numbers, read as real numbers when they occur in an
inequality with real numbers. For $x\in\R$ with $x\ge0$, $\cl x$ and $\fl x$ are the least natural
number at least $x$ and the greatest natural number at most $x$; for $x<0$ both are $0$. For $N\in\N$
and $x\in\R$, $N^x$ is the real power of the real number $N$, with $0^x=0$ for $x\ne0$ and $0^0=1$.
We write $\pos x=\max(x,0)$, and $\ind E$ for the indicator of $E$. Differences in real-valued
information and probability formulas are real differences. Natural-number subtraction is truncated
at zero.

Logarithms are natural. The logarithm is extended to all of $\R$ by $\log0=0$ and
$\log x=\log\abs x$ for $x<0$, and division of real numbers is total, with $a/0=0$; we write
$\eta(x)=-x\log x$ for $x\in\R$, so that $\eta(0)=0$. We split logarithms of products and quotients
on the positive support. Identities involving zero masses are interpreted using the conventions
above and checked separately.

A property of $N$ holds \emph{eventually in $N$} if there is $N_0\in\N$ such that it holds for every
$N\in\N$ with $N\ge N_0$, and it holds \emph{for infinitely many $N$} if for every $N_0\in\N$ it holds
for some $N\ge N_0$. A property of $\varepsilon$ holds \emph{for every sufficiently small
$\varepsilon>0$} if there is $t>0$ such that it holds for every $\varepsilon$ with $0<\varepsilon<t$,
and it holds \emph{for arbitrarily small $\varepsilon>0$} if for every $t>0$ it holds for some
$\varepsilon$ with $0<\varepsilon<t$.

\subsection{Laws and information quantities}\label{sec:defs-notation}

Let $\Omega$ be a finite set and $\mu\colon\Omega\to\R$. The function $\mu$ is a \emph{law} if
$\mu(\omega)\ge0$ for every $\omega\in\Omega$ and $\sum_{\omega\in\Omega}\mu(\omega)=1$. For a set
$S$, a map $F\colon\Omega\to S$ and $s\in S$, the \emph{mass} of $s$ under $F$ is
$p_F(s)=\sum_{\omega\in\Omega,\ F(\omega)=s}\mu(\omega)$, and
$\supp F=\{F(\omega):\omega\in\Omega,\ \mu(\omega)>0\}\subseteq F(\Omega)$ is the \emph{positive
image} of $F$. For maps $F,G,W$ on $\Omega$ we write $(F,G)$ and $(F,G,W)$ for the maps
$\omega\mapsto(F(\omega),G(\omega))$ and $\omega\mapsto(F(\omega),(G(\omega),W(\omega)))$, and
$p_{F,G}(f,g)=p_{(F,G)}(f,g)$, $p_{F,G,W}(f,g,w)=p_{(F,G,W)}(f,(g,w))$; the conditional probability
is $\cp FG(f\mid g)=p_{F,G}(f,g)/p_G(g)$, which is $0$ where $p_G(g)=0$. In sums over $\omega$
we abbreviate $p_F(F(\omega))$ to $p_F(F)$, and similarly $p_{F,G}(F,G)$. The function $\mu$ is
omitted from the notation; it is always clear from the context.

The \emph{entropy} of $F$ is $\Ent F=\sum_{s\in F(\Omega)}\eta(p_F(s))$, the sum over the image
$F(\Omega)$ of $F$, and the \emph{conditional entropy}, the \emph{mutual information} and the
\emph{conditional mutual information} are
\[
\CEnt FG=\Ent{F,G}-\Ent G,\qquad \MI FG=\Ent F+\Ent G-\Ent{F,G},
\]
\[
\CMI FGW=\Ent{F,W}+\Ent{G,W}-\Ent W-\Ent{F,G,W}.
\]
For maps $U,V,A,B$ on $\Omega$ the \emph{Ingleton deficit} of $(U,V,A,B)$ is
\[
\Delta=\Delta(U,V,A,B)=\MI UV-\CMI UVA-\CMI UVB-\MI AB ;
\]
we write $J=\MI UV$ and call
$e_1=\CMI UAV$, $e_2=\CMI VAU$, $e_3=\CMI UBV$, $e_4=\CMI VBU$ the four \emph{errors} of
$(U,V,A,B)$. For $t\in\R$ the errors are \emph{at most $t$} if $e_i\le t$ for $i=1,2,3,4$. For
$d\in\N$, a set $T$ and maps $U\colon\Omega\to\Ftwo^d$ and $W\colon\Omega\to T$, the map $U$ is
\emph{uniform and independent of $W$} if $p_{U,W}(u,w)=p_W(w)/2^d$ for all $u\in\Ftwo^d$ and
$w\in T$.

The following standard facts of finite probability are used throughout.

\begin{lemma}\label{lem:fibres}
Let $\Omega$ be a finite set, $\mu\colon\Omega\to\R$, and let $F\colon\Omega\to S$ and
$G\colon\Omega\to T$ be maps. In \textup{(a)} to \textup{(g)} assume $\mu(\omega)\ge0$ for every
$\omega\in\Omega$.
\begin{enumerate}[label=(\alph*)]
\item For $s\in\supp F$ one has $p_F(s)>0$, and for $s\in S\setminus\supp F$ one has $p_F(s)=0$.
\item Let $s\in S$ and $t\in T$. If $G(\omega)=t$ for every $\omega$ with $F(\omega)=s$, then
$p_F(s)\le p_G(t)$. If $\mu$ is a law, then $p_F(s)\le1$.
\item For every function $\varphi\colon S\to\R$,
\[
\sum_{\omega\in\Omega}\mu(\omega)\varphi(F(\omega))=\sum_{s\in\supp F}p_F(s)\varphi(s),\qquad
\sum_{\omega\in\Omega}\mu(\omega)\frac{\varphi(F(\omega))}{p_F(F(\omega))}=\sum_{s\in\supp F}\varphi(s),
\]
and if $\mu$ is a law, then $\sum_{s\in\supp F}p_F(s)=1$.
\item $\Ent F=\sum_{\omega\in\Omega}\mu(\omega)\bigl(-\log p_F(F(\omega))\bigr)$.
\item For every $t\in T$, $\sum_{s\in\supp F}p_{F,G}(s,t)=p_G(t)$.
\item Let $F'\colon\Omega\to S'$ be a map such that for all $\omega,\omega'\in\Omega$ with
$\mu(\omega)>0$ and $\mu(\omega')>0$ one has $F(\omega)=F(\omega')$ if and only if
$F'(\omega)=F'(\omega')$. Then $\Ent F=\Ent{F'}$.
\item Let $U,V,A,B$ and $U',V',A',B'$ be maps on $\Omega$ such that for all
$\omega,\omega'\in\Omega$ one has $U(\omega)=U(\omega')$ if and only if $U'(\omega)=U'(\omega')$,
and the same for $V,V'$, for $A,A'$ and for $B,B'$. Then $\CEnt UV=\CEnt{U'}{V'}$,
$\MI UV=\MI{U'}{V'}$, $\CMI UVA=\CMI{U'}{V'}{A'}$ and
$\Delta(U,V,A,B)=\Delta(U',V',A',B')$, and for every $t\in\R$, if the errors of $(U,V,A,B)$ are
at most $t$, then the errors of $(U',V',A',B')$ are at most $t$.
\item For a map $F\colon\Omega\to S$ let $\hat F\colon\Omega\to F(\Omega)$, $\hat F(\omega)=F(\omega)$,
be its \emph{image factorisation}. Then $\hat F(\omega)=\hat F(\omega')$ if and only if
$F(\omega)=F(\omega')$, for all $\omega,\omega'\in\Omega$. Let $U\colon\Omega\to S_1$,
$V\colon\Omega\to S_2$ and $K\in\R$ be such that
$\card{\{U(\omega):V(\omega)=v,\ \mu(\omega)>0\}}\le K$ for every $v\in S_2$. Then
$\card{\{\hat U(\omega):\hat V(\omega)=v,\ \mu(\omega)>0\}}\le K$ for every $v\in V(\Omega)$.
\end{enumerate}
\end{lemma}

In \cref{lem:fibres}, parts (a), (c), (d) and (e) group the sum over $\omega$ by the values of $F$,
after discarding the terms with $\mu(\omega)=0$, and (b) holds because the fibre of $s$ under $F$
lies in the fibre of $t$ under $G$ and $\mu\ge0$; parts (f) and (g) compare the two sums of (d) term by
term, since maps inducing the same equality relation on the positive support have the same masses
there; and (h) holds because $\hat F(\omega)$ and $F(\omega)$ determine each other.

\begin{lemma}\label{lem:logbounds}
Let $\Omega$ be a finite set, $\mu\colon\Omega\to\R$, and let $F,G,W$ be maps on $\Omega$.
\begin{enumerate}[label=(\alph*)]
\item If $w,g\colon\Omega\to\R$ satisfy $w(\omega)\ge0$ for every $\omega$ and $g(\omega)>0$ for
every $\omega$ with $w(\omega)>0$, then
\[
\sum_{\omega}w(\omega)\log g(\omega)\le\Bigl(\sum_\omega w(\omega)\Bigr)
\log\frac{\sum_\omega w(\omega)g(\omega)}{\sum_\omega w(\omega)} .
\]
\item If $\mu$ is a law and $g\colon\Omega\to\R$ satisfies $g(\omega)>0$ for every $\omega$ with
$\mu(\omega)>0$, then $\sum_\omega\mu(\omega)\log g(\omega)\le\log\sum_\omega\mu(\omega)g(\omega)$.
\item If $\mu$ is a law, then $0\le\Ent F\le\log\card{\supp F}$.
\item If $\mu(\omega)\ge0$ for every $\omega$, then $\CEnt FG\ge0$.
\item If $\mu(\omega)\ge0$ for every $\omega$, then
\[
\MI FG=\sum_\omega\mu(\omega)\log\frac{p_{F,G}(F,G)}{p_F(F)\,p_G(G)},\qquad
\CMI FGW=\sum_\omega\mu(\omega)\log\frac{p_{F,G,W}(F,G,W)\,p_W(W)}{p_{F,W}(F,W)\,p_{G,W}(G,W)} .
\]
\item If $\mu$ is a law and $a,b\colon\Omega\to\R$ satisfy $a(\omega)>0$ and $b(\omega)>0$ for
every $\omega$ with $\mu(\omega)>0$, and $\sum_\omega\mu(\omega)b(\omega)/a(\omega)\le1$, then
$\sum_\omega\mu(\omega)\log(a(\omega)/b(\omega))\ge0$.
\item If $\mu$ is a law, then $\MI FG\ge0$, $\CMI FGW\ge0$,
\[
\sum_\omega\mu(\omega)\frac{p_F(F)\,p_G(G)}{p_{F,G}(F,G)}\le1
\qquad\text{and}\qquad
\sum_\omega\mu(\omega)\pos{\log\frac{p_{F,G}(F,G)}{p_F(F)\,p_G(G)}}\le\MI FG+1 .
\]
\end{enumerate}
\end{lemma}

In \cref{lem:logbounds}, part (a) follows from $\log x\le x-1$ at
$x=g(\omega)\sum_\omega w/\sum_\omega wg$, and (b) is its case $w=\mu$; (c) to (e) follow from
\cref{lem:fibres}(a) to (d), with (b) for the upper bound in (c), the masses being positive at every $\omega$ with $\mu(\omega)>0$; (f)
is (b) applied to $b/a$; in (g) the two sums $\sum_\omega\mu(\omega)b/a$ for the mutual informations
are at most $1$ by the second identity of \cref{lem:fibres}(c) and by \cref{lem:fibres}(e), (f) then
gives nonnegativity, and the last bound follows from $\pos x=x+\pos{-x}$ and $\pos{\log x}\le x$ for
$x\ge0$.

\subsection{Palette parity laws}

\begin{definition}\label{def:restrict}
Let $d\in\N$ and $F\subseteq\nset d$. For $u\in\Ftwo^d$ let
\[
\rp F(u)=\Bigl(u^F,\ \sum_{i\in F}u_i\Bigr)\in\Ftwo^d\times\Ftwo,\qquad
u^F_i=\begin{cases}0,&i\in F,\\ u_i,&i\notin F,\end{cases}
\]
the vector of the coordinates of $u$ outside $F$, filled with zeros on $F$, together with the sum
in $\Ftwo$ of the coordinates of $u$ in $F$.
\end{definition}

\needspace{16\baselineskip}
\begin{definition}\label{def:palette}
For $c,\varepsilon,\tau\in\R$ let $\Pal(c,\varepsilon,\tau)$ be the statement that there exist a
finite set $\Omega$, a function $\mu\colon\Omega\to\R$, $d\in\N$, sets $S$ and $T$, maps
\[
X\colon\Omega\to S,\quad Y\colon\Omega\to T,\quad Z\colon\Omega\to\nset d,\quad
U\colon\Omega\to\Ftwo^d
\]
and maps $P\colon S\to\{F:F\subseteq\nset d\}$ and $Q\colon T\to\{F:F\subseteq\nset d\}$, written
$x\mapsto P_x$ and $y\mapsto Q_y$, such that, with
\[
V(\omega)=U(\omega)+\ev{Z(\omega)},\quad
A(\omega)=\bigl(X(\omega),\rp{P_{X(\omega)}}(U(\omega))\bigr),\quad
B(\omega)=\bigl(Y(\omega),\rp{Q_{Y(\omega)}}(U(\omega))\bigr),
\]
and $M=\MI UV+\tau$, the following hold:
\begin{enumerate}[label=(\roman*)]
\item $\mu$ is a law;
\item $U$ is uniform and independent of $(X,Y,Z)$;
\item $P_{X(\omega)}\cap Q_{Y(\omega)}=\{Z(\omega)\}$ for every $\omega\in\Omega$ with $\mu(\omega)>0$;
\item $M>0$;
\item $e_1=\CMI UAV\le\varepsilon M$ and $e_3=\CMI UBV\le\varepsilon M$;
\item $c\varepsilon\log(1/\varepsilon)M\le\Delta(U,V,A,B)$.
\end{enumerate}
A tuple $(\Omega,\mu,d,S,T,X,Y,Z,U,P,Q)$ with these properties is a \emph{palette parity law} for
$(c,\varepsilon,\tau)$; the maps $V,A,B$ and the number $M$ are those defined from it.
\end{definition}

For $c\in\R$ we write $\Pz(c)$ for the statement that $\Pal(c,\varepsilon,0)$ holds for every
sufficiently small $\varepsilon>0$, and $\Pp(c)$ for the statement that for every sufficiently small
$\varepsilon>0$ there is $\tau\ge0$ with $\Pal(c,\varepsilon,\tau)$. In full, $\Pz(c)$ says that
there is $t>0$ such that $\Pal(c,\varepsilon,0)$ for every $\varepsilon$ with $0<\varepsilon<t$, and
$\Pp(c)$ says that there is $t>0$ such that for every $\varepsilon$ with $0<\varepsilon<t$ some
$\tau\ge0$ satisfies $\Pal(c,\varepsilon,\tau)$; the number $\tau$ may depend on $\varepsilon$.

\subsection{Graphs}

A bipartite graph with sides $L$ and $R$ is given by a finite set $E\subseteq L\times R$ of edges;
the two sides are separate sets, also when $L=R$. A colouring is a function $\chi\colon L\times R\to\N$,
defined on all pairs. The set $\chi(E)$ is the set of colours used on $E$, and we write
$E_i=\{e\in E:\chi(e)=i\}$ for $i\in\N$.

\begin{definition}\label{def:partition}\label{def:rs}
Let $L,R$ be sets, $E\subseteq L\times R$ finite and $\chi\colon L\times R\to\N$. The pair
$(E,\chi)$ is an \emph{induced matching decomposition} if
\begin{enumerate}[label=(\roman*)]
\item for all $e,e'\in E$ with $\chi(e)=\chi(e')$ and $e\ne e'$, the edges $e$ and $e'$ differ in
both coordinates;
\item for all $x,x'\in L$ and $y,y'\in R$ with $(x,y),(x,y'),(x',y)\in E$ and
$\chi(x,y')=\chi(x',y)$, one has $\chi(x,y)=\chi(x,y')$.
\end{enumerate}
For $N\in\N$, an induced matching decomposition with $L=R=\nset N$ is an \emph{induced matching
partition} on $\nset N$. Let $k,s\in\R$. For sets $L,R$, $\RSLR LR(k,s)$ is the statement that
there is an induced matching decomposition $(E,\chi)$ with $E\subseteq L\times R$ such that
\[
k\le\card{\chi(E)}\qquad\text{and}\qquad s\le\card{E_i}\ \text{for every }i\in\chi(E).
\]
For $N\in\N$, $\RS N(k,s)$ is the statement that there is an induced matching partition $(E,\chi)$
on $\nset N$ with the same two properties, and $\RSa N(k,s)$ is the statement that there is an
induced matching partition $(E,\chi)$ on $\nset N$ with
\[
k\le\card{\chi(E)}\qquad\text{and}\qquad s\,\card{\chi(E)}\le\card E .
\]
For $\alpha,\delta\in\R$ we write
\[
\RSd N\delta(\alpha)=\RS N\bigl(N^{1/2+\delta},\alpha N\bigr),\qquad
\RSad N\delta(\alpha)=\RSa N\bigl(N^{1/2+\delta},\alpha N\bigr).
\]
\end{definition}

In (ii) the vertices $x'=x$ and $y'=y$ are allowed. The average-size condition is the product
inequality $s\card{\chi(E)}\le\card E$. For all sets $L,R$, finite $E\subseteq L\times R$ and
$\chi\colon L\times R\to\N$, the pair $(E,\chi)$ is an induced matching decomposition if and only if
for every $i\in\N$ two distinct edges of $E_i$ differ in both coordinates and every $(x,y)\in E$
such that $x$ is the first coordinate of an edge of $E_i$ and $y$ is the second coordinate of an
edge of $E_i$ satisfies $\chi(x,y)=i$; that is, each $E_i$ is an induced matching of the graph $E$.

Let $(E,\chi)$ be an induced matching decomposition, $M=\card E$ and
$k=\card{\chi(E)}$. The degrees of the two endpoints of every edge sum to at most $k+1$, since
the colours at $x$ and the colours at $y$ are distinct within each side and the two sets share only
$\chi(x,y)$. If $L$ and $R$ are finite, summing over the edges and using $\sum_x\deg(x)^2\ge M^2/\card L$ and
$\sum_y\deg(y)^2\ge M^2/\card R$ gives $M^2/\card L+M^2/\card R\le(k+1)M$. For an induced matching partition on
$\nset N$ with $N>0$ and $M>0$ this gives $2M^2/N\le(k+1)M$ and $M/(Nk)\le1/2+1/(2k)$, and for
$k,\alpha\in\R$ with $k\ge1$, $\RSa N(k,\alpha N)$ implies $\alpha\le1/2+1/(2k)$.

\subsection{General laws}

\begin{definition}\label{def:general}
For $C,c,R\in\R$ let $\Dlaw(C,c,R)$ be the statement that there exist a finite set $\Omega$, a
function $\mu\colon\Omega\to\R$, sets $S_1,S_2,S_3,S_4$ and maps
$U\colon\Omega\to S_1$, $V\colon\Omega\to S_2$, $A\colon\Omega\to S_3$, $B\colon\Omega\to S_4$
such that
\begin{enumerate}[label=(\roman*)]
\item $\mu$ is a law;
\item the four errors $e_1,e_2,e_3,e_4$ of $(U,V,A,B)$ are at most $C$;
\item $cR\le\Delta(U,V,A,B)$;
\item $\CEnt VU\le CR$;
\item for every $v\in S_2$,
\[
\card{\{U(\omega):\omega\in\Omega,\ V(\omega)=v,\ \mu(\omega)>0\}}\le e^{CR}.
\]
\end{enumerate}
\end{definition}

We compute the information quantities of a palette parity law in terms of the triple $(X,Y,Z)$
alone (\cref{prop:palette}). Throughout, $\Omega$ is a finite set and $\mu\colon\Omega\to\R$.

\subsection{Uniform masks}\label{sec:parity-masks}

For $d\in\N$, a set $T$, $U\colon\Omega\to\Ftwo^d$ and $W\colon\Omega\to T$ consider the identity
\begin{equation*}
(\ast)\qquad
\sum_{\omega\in\Omega}\mu(\omega)\,F\bigl(U(\omega),W(\omega)\bigr)
=\sum_{\omega\in\Omega}\mu(\omega)\,\frac{1}{2^d}\sum_{u\in\Ftwo^d}F\bigl(u,W(\omega)\bigr)
\qquad\text{for every }F\colon\Ftwo^d\times T\to\R .
\end{equation*}
If $\mu\ge0$ and $U$ is uniform and independent of $W$, then $(\ast)$ holds, by the expectation
formula of \cref{lem:fibres}(c) applied to $(U,W)$ and to $W$; conversely, if $(\ast)$ holds, then
$U$ is uniform and independent of $\varphi\circ W$ for every map $\varphi$ on $T$ (apply $(\ast)$ to
indicators), and $(\ast)$ also holds with $\omega\mapsto U(\omega)+e(W(\omega))$ in place of $U$ for
every $e\colon T\to\Ftwo^d$, since $u\mapsto u+e(w)$ permutes $\Ftwo^d$.
If $\mu$ is a law and $U$ is uniform and independent of $W$, then $\Ent{U,W}=d\log2+\Ent W$, since
$-\log p_{U,W}(U,W)=d\log2-\log p_W(W)$ at points of positive mass, and therefore
$\Ent f=d\log2+\Ent W$ for every map $f$ on $\Omega$ such that, for all $\omega,\omega'$ of positive
mass, $f(\omega)=f(\omega')$ holds exactly when $U(\omega)=U(\omega')$ and $W(\omega)=W(\omega')$
(\cref{lem:fibres}(f)).
If $\mu$ is a law and $(\ast)$ holds, then $\Ent U=d\log2$: by the first sentence $U$ is uniform
and independent of a constant map $\star$, and $\Ent{U}=\Ent{U,\star}=d\log2+\Ent\star=d\log2$.

\subsection{The palette identities}\label{sec:parity-identities}

The next statement uses only clauses (i) to (iii) of \cref{def:palette}.

\begin{proposition}\label{prop:palette}
Let $\mu$ be a law on $\Omega$, $d\in\N$, let $S,T$ be sets, and let $X\colon\Omega\to S$,
$Y\colon\Omega\to T$, $Z\colon\Omega\to\nset d$, $U\colon\Omega\to\Ftwo^d$,
$P\colon S\to\{F:F\subseteq\nset d\}$ and $Q\colon T\to\{F:F\subseteq\nset d\}$. Define $V,A,B$ as
in \cref{def:palette}. Suppose that $U$ is uniform and independent of $(X,Y,Z)$ and that
$P_{X(\omega)}\cap Q_{Y(\omega)}=\{Z(\omega)\}$ for every $\omega$ with $\mu(\omega)>0$. Then
\[
\MI UV=d\log2-\Ent Z,\qquad
\CMI UAV=\CMI VAU=\MI XZ,\qquad
\CMI UBV=\CMI VBU=\MI YZ,
\]
\[
\Delta(U,V,A,B)=\Ent Z-\MI XZ-\MI YZ-\MI XY .
\]
\end{proposition}

\begin{proof}
Write $u_0=d\log2$ and $W=(X,Y,Z)$. By \cref{sec:parity-masks}, $(\ast)$ holds for $U$ and $W$,
and, with $e(x,y,z)=\ev z$, for $V$ and $W$; hence $U$ and $V$ are uniform and independent of every
function of $W$, and $\Ent U=\Ent V=u_0$.

We use four elementary facts. First, $\ev z+\ev z=0$, hence $U=V+\ev Z$. Second, $\ev z=\ev{z'}$
implies $z=z'$, so $(U,V)$ determines $Z$. Third, if $z\in F\subseteq\nset d$, then $\rp F(u+\ev z)$
has the same first component as $\rp F(u)$ and second component $\sum_{i\in F}u_i+1$. Fourth, if
$\mu(\omega)>0$, then $Z(\omega)\in P_{X(\omega)}$ and $Z(\omega)\in Q_{Y(\omega)}$. By the first,
third and fourth facts, at points of positive mass $A$ is a function of $(X,V)$ as well as of
$(X,U)$, and likewise $B$ is a function of $(Y,V)$ and of $(Y,U)$.

Each entropy in the following table equals $u_0+\Ent g$ by \cref{sec:parity-masks}, applied to the
mask $U$ or $V$ of the third column and the map $g$ of the fourth: on points of positive mass the
maps of the second column and the pair (mask, $g$) determine each other, by the four facts. Rows
(E2) to (E4) also hold with $(Y,B,Q)$ in place of $(X,A,P)$.
\begin{center}
\begin{tabular}{llll}
& entropies & mask & $g$\\
(E1) & $\Ent{U,V}=\Ent{V,U}$ & $U$ & $Z$\\
(E2) & $\Ent{U,A}=\Ent{A,U}$ & $U$ & $X$\\
(E3) & $\Ent{V,A}=\Ent{A,V}$ & $V$ & $X$\\
(E4) & $\Ent{U,V,A}=\Ent{U,A,V}=\Ent{V,A,U}$ & $U$ & $(X,Z)$\\
(E5) & $\Ent{A,B}$ & $U$ & $(X,Y)$
\end{tabular}
\end{center}
Only (E5) needs an argument beyond the four facts, namely the recovery of $U$ from $(A,B)$. Clearly
$(U,X,Y)$ determines $(A,B)$. Conversely let $\mu(\omega),\mu(\omega')>0$ with
$A(\omega)=A(\omega')$ and $B(\omega)=B(\omega')$. Then $X(\omega)=X(\omega')=x$ and
$Y(\omega)=Y(\omega')=y$. If $i\notin P_x$, the first components of $\rp{P_x}(U(\omega))$ and
$\rp{P_x}(U(\omega'))$ give $U(\omega)_i=U(\omega')_i$, and likewise if $i\notin Q_y$. The only
remaining coordinate is $i=Z(\omega)$, the element of $P_x\cap Q_y$. Every $j\in P_x\setminus\{i\}$
lies outside $Q_y$, so $U(\omega)_j=U(\omega')_j$, and subtracting these terms from the equal sums
$\sum_{j\in P_x}U(\omega)_j=\sum_{j\in P_x}U(\omega')_j$ gives $U(\omega)_i=U(\omega')_i$. Hence
$U(\omega)=U(\omega')$.

Substituting into the definitions of \cref{sec:defs-notation},
\[
\MI UV=\Ent U+\Ent V-\Ent{U,V}=2u_0-(u_0+\Ent Z)=u_0-\Ent Z,
\]
\[
\CMI UAV=\Ent{U,V}+\Ent{A,V}-\Ent V-\Ent{U,A,V}=\Ent Z+\Ent X-\Ent{X,Z}=\MI XZ,
\]
and in the same way $\CMI VAU=\Ent{V,U}+\Ent{A,U}-\Ent U-\Ent{V,A,U}=\MI XZ$ and
$\CMI UBV=\CMI VBU=\MI YZ$. Further
$\CMI UVA=\Ent{U,A}+\Ent{V,A}-\Ent A-\Ent{U,V,A}=u_0+2\Ent X-\Ent{X,Z}-\Ent A$, likewise
$\CMI UVB=u_0+2\Ent Y-\Ent{Y,Z}-\Ent B$, and $\MI AB=\Ent A+\Ent B-u_0-\Ent{X,Y}$. Hence
\[
\Delta=-\Ent Z-2\Ent X-2\Ent Y+\Ent{X,Z}+\Ent{Y,Z}+\Ent{X,Y},
\]
the terms $\Ent A$, $\Ent B$ and $u_0$ cancelling, and this equals
$\Ent Z-\MI XZ-\MI YZ-\MI XY$.
\end{proof}

\begin{remark}\label{rem:extra-colours}
Replace the singleton condition of \cref{prop:palette} by the condition that
$Z(\omega)\in P_{X(\omega)}\cap Q_{Y(\omega)}$ for every $\omega$ with $\mu(\omega)>0$, keep the other
hypotheses, and put $m(\omega)=\card{P_{X(\omega)}\cap Q_{Y(\omega)}}$. Then the identities of
\cref{prop:palette} for $\MI UV$ and the four errors hold unchanged, and
\[
\Delta(U,V,A,B)=\Ent Z-\MI XZ-\MI YZ-\MI XY-\Bigl(\sum_{\omega\in\Omega}\mu(\omega)m(\omega)-1\Bigr)\log2 .
\]
\end{remark}

\begin{proof}
The proof of \cref{prop:palette} uses the singleton condition before (E5) only through the fourth
fact, $Z(\omega)\in P_{X(\omega)}$ and $Z(\omega)\in Q_{Y(\omega)}$, so $\Ent U=\Ent V=u_0$, (E1) to
(E4) and the identities for $\MI UV$ and the errors hold as before. Only $\Ent{A,B}$ changes. For
$K\subseteq\nset d$, $\rp K(u)=\rp K(u')$ holds exactly when $u_i=u'_i$ for $i\notin K$ and
$\sum_{i\in K}u_i=\sum_{i\in K}u'_i$. For $P,Q\subseteq\nset d$ the pair $(\rp P(u),\rp Q(u))$
therefore determines $\rp{P\cap Q}(u)$ and is determined by it, since
$\sum_{i\in P}u_i=\sum_{i\in P\setminus Q}u_i+\sum_{i\in P\cap Q}u_i$ and likewise for $Q$. Hence
$(A,B)$ induces the same equality relation as $G=((X,Y),\rp{K_{X,Y}}(U))$ with
$K_{x,y}=P_x\cap Q_y$, and $\Ent{A,B}=\Ent G$ by \cref{lem:fibres}(f). If $z\in K$, the set
$\{u:\rp K(u)=\rp K(w)\}$ has $2^{\card K-1}$ elements for every $w\in\Ftwo^d$: the coordinates
in $K\setminus\{z\}$ are free and the coordinate $z$ is fixed by the sum. Applying $(\ast)$ for $U$
and $(X,Y)$ (\cref{sec:parity-masks}) to the indicator of $G=((x,y),s)$ gives
$p_G((x,y),s)=p_{X,Y}(x,y)\card{\{u:\rp{K_{x,y}}(u)=s\}}/2^d$. At $\omega$ with $\mu(\omega)>0$ the set
$K_{X(\omega),Y(\omega)}$ contains $Z(\omega)$, so
$p_G(G(\omega))=p_{X,Y}(X(\omega),Y(\omega))\,2^{m(\omega)-1-d}$, and by \cref{lem:fibres}(d)
\[
\Ent{A,B}=\Ent{X,Y}+\sum_\omega\mu(\omega)(d+1-m(\omega))\log2
=u_0+\Ent{X,Y}-\Bigl(\sum_\omega\mu(\omega)m(\omega)-1\Bigr)\log2 .
\]
In the computation of $\Delta$ in the proof of \cref{prop:palette}, $\Ent{A,B}$ enters with
sign $+$ through $-\MI AB$, which gives the formula.
\end{proof}

We now prove the implication from graphs to palette parity laws and assemble
\cref{thm:equivalence}. A single induced matching partition is turned into a palette parity law
by sampling a uniform edge and an independent uniform mask (\cref{lem:one-graph}); the entropies
of this law follow from \cref{prop:palette}, and the numerical clauses of \cref{def:palette}
reduce to inequalities between $\log N$, $\log\card E$ and the number of colours. In
\cref{prop:reverse} the number of colours is chosen first, as a function of $\varepsilon$, and
the size of the graph is chosen after it; no padding is needed.

\subsection{One graph}\label{sec:graphlaws-one}

\begin{lemma}\label{lem:one-graph}
Let $N,d\in\N$, let $(E,\chi)$ be an induced matching partition on $\nset N$ with
$E\ne\emptyset$ and $\card{\chi(E)}=d$, and let $c,\varepsilon\in\R$. Suppose that for all real
numbers $x,y,z$ with $x\le\log N$, $y\le\log N$ and $0\le z\le\log d$ one has
\begin{gather*}
0<d\log2-z,\qquad
x+z-\log\card E\le\varepsilon(d\log2-z),\qquad
y+z-\log\card E\le\varepsilon(d\log2-z),\\
c\varepsilon\log(1/\varepsilon)(d\log2-z)\le3\log\card E-z-2x-2y .
\end{gather*}
Then $\Pal(c,\varepsilon,0)$ holds.
\end{lemma}

\begin{proof}
Choose a bijection $\theta\colon\chi(E)\to\nset d$. Take $\Omega=E\times\Ftwo^d$, where $E$ is
regarded as a finite set, the constant function $\mu=1/(\card E\,2^d)$, which is a law since
$E\ne\emptyset$, the sets $S=T=\nset N$ and, for $\omega=((x,y),u)$,
\[
X(\omega)=x,\quad Y(\omega)=y,\quad Z(\omega)=\theta(\chi(x,y)),\quad U(\omega)=u,
\]
together with the incident colour sets
\[
P_x=\{z\in\nset d:\ \chi(e)=\theta^{-1}(z)\text{ for some }e\in E\text{ with first coordinate }x\},
\]
and $Q_y$ defined in the same way with the second coordinate $y$.
Clause (i) of \cref{def:palette} holds. For every map $g$ on $E$ and all $u,w$, the set of
$(e,v)\in\Omega$ with $(v,g(e))=(u,w)$ is $\{g=w\}\times\{u\}$, which has $2^{-d}$ times as many
elements as $\{g=w\}\times\Ftwo^d$; so, with respect to every constant function on $\Omega$ in place
of $\mu$, the map $U$ is uniform and independent of $g$ composed with the first projection. With
$g(e)=(e_1,e_2,\theta(\chi(e)))$ this is clause (ii).
For clause (iii) let $\omega=((x,y),u)$. The edge $(x,y)$ itself shows $Z(\omega)\in P_x\cap Q_y$.
Conversely, if $z\in P_x\cap Q_y$, there are edges $(x,y_1),(x_2,y)\in E$ with
$\chi(x,y_1)=\theta^{-1}(z)=\chi(x_2,y)$, and clause (ii) of \cref{def:partition}, applied to
$(x,y),(x,y_1),(x_2,y)\in E$, gives $\chi(x,y)=\theta^{-1}(z)$, that is, $z=Z(\omega)$.

By \cref{prop:palette}, $M=\MI UV=d\log2-\Ent Z$, $e_1=\MI XZ$, $e_3=\MI YZ$ and
$\Delta=\Ent Z-\MI XZ-\MI YZ-\MI XY$. For every injective map $g$ on $E$, every value of $g$
composed with the first projection has mass $2^d/(\card E\,2^d)$, so its entropy is $\log\card E$
(\cref{lem:fibres}(d)).
Hence $\Ent{X,Y}=\log\card E$. Moreover $(X,Z)(\omega)=(X,Z)(\omega')$ holds if and only if
$(X,Y)(\omega)=(X,Y)(\omega')$: equal edges have equal colours, and two edges with the same first
coordinate and the same colour are equal by clause (i) of \cref{def:partition}. So
$\Ent{X,Z}=\log\card E$ by \cref{lem:fibres}(f), and in the same way $\Ent{Y,Z}=\log\card E$.

Put $x=\Ent X$, $y=\Ent Y$ and $z=\Ent Z$. By \cref{lem:logbounds}(c), $x\le\log N$, $y\le\log N$
and $0\le z\le\log d$, so the hypothesis applies to $(x,y,z)$. By the definitions of
\cref{sec:defs-notation},
$\MI XZ=x+z-\log\card E$, $\MI YZ=y+z-\log\card E$ and $\MI XY=x+y-\log\card E$, so that
$M=d\log2-z$ and $\Delta=3\log\card E-z-2x-2y$, and the four inequalities of the hypothesis are
clauses (iv) to (vi) of \cref{def:palette} for $(c,\varepsilon,0)$.
\end{proof}

\subsection{The reverse implication}\label{sec:graphlaws-reverse}

\begin{proposition}\label{prop:reverse}
Let $\alpha,\delta\in\R$ with $\alpha>0$ and $\delta>0$, and let $N_0\in\N$. Suppose that
$\RSad N\delta(\alpha)$ holds for every $N\in\N$ with $N\ge N_0$. Then there is $c>0$ with
\[
c=\frac{\delta}{3(1+2\delta)\log(2/\min(\alpha,1))}
\]
and there is $\varepsilon_0>0$ such that $\Pal(c,\varepsilon,0)$ holds for every $\varepsilon$
with $0<\varepsilon<\varepsilon_0$.
\end{proposition}

\begin{proof}
Put $a=\min(\alpha,1)$ and $t=\log(2/a)$, so that $0<a\le1$, $\log a=\log2-t\le0$ and
$t\ge\log2$. We first record a calculation that is used again in the proof of
\cref{cor:subsequences}.

Claim. Let $N,d\in\N$ with $N\ge1$ and $d\ge4$, let $(E',\chi)$ be an induced matching partition on
$\nset N$ with $\card{\chi(E')}=d$ and $aNd\le\card{E'}$, and let $\varepsilon,c\in\R$ with
$0<\varepsilon\le1$, $c\ge0$, $2t\le\varepsilon d\log2$ and
$c\varepsilon\log(1/\varepsilon)\,d\log2\le3\log a-\log N+2\log d$. Then $\Pal(c,\varepsilon,0)$.

Indeed $E'\ne\emptyset$ and $\log a+\log N+\log d\le\log\card{E'}$. Let $x,y\le\log N$ and
$0\le z\le\log d$, and put $M=d\log2-z$. Since $\log d\le d\log2/2$ for $d\ge4$, by
$\log(d/4)\le d/4-1$ and $\log2>1/2$, we have $\frac12d\log2\le M\le d\log2$, so $M>0$ and $\varepsilon M\ge t$.
Then $x+z-\log\card{E'}\le\log N+\log d-\log\card{E'}\le-\log a\le t\le\varepsilon M$, and
likewise for $y$. As $\log(1/\varepsilon)\ge0$,
\[
c\varepsilon\log(1/\varepsilon)M\le c\varepsilon\log(1/\varepsilon)\,d\log2\le3\log a-\log N+2\log d
\le3\log\card{E'}-z-2x-2y ,
\]
and \cref{lem:one-graph} gives $\Pal(c,\varepsilon,0)$.

Now put $\rho=2/(1+2\delta)$, so that $0<\rho<2$ and $\rho(1/2+\delta)=1$, and $c=(2-\rho)/(12t)$,
which is the stated value since $2-\rho=4\delta/(1+2\delta)$. Let
\[
K=\max\Bigl\{\frac{\log2+3t}{\frac34(2-\rho)},\ \frac{\log(N_0+1)}{\rho}\Bigr\},\qquad
\varepsilon_0=\min\{1/2,\ e^{-K}\}>0 ,
\]
fix $\varepsilon\in(0,\varepsilon_0)$ and put $L=\log(1/\varepsilon)$; then $L>K$ and $L>0$. Let
$d=\cl{2t/(\varepsilon\log2)}$, so that $2t\le\varepsilon d\log2\le2t+\varepsilon\log2\le3t$;
then $\varepsilon d\ge2$, hence $d\ge2/\varepsilon>4$ and $\log d\ge L$. Let $N=\cl{d^\rho}$. Then
$\log N\le\log2+\rho\log d$, $N\ge d^\rho\ge e^{\rho L}\ge N_0+1$, and
$d=(d^\rho)^{1/2+\delta}\le N^{1/2+\delta}$. By hypothesis there is an induced matching partition
$(E,\chi)$ on $\nset N$ with $N^{1/2+\delta}\le\card{\chi(E)}$ and $\alpha N\card{\chi(E)}\le\card E$,
and \cref{lem:averages}(c) gives $(E',\chi)$ with $\card{\chi(E')}=d$ and $aNd\le\alpha Nd\le\card{E'}$.
Finally $c\varepsilon L\,d\log2\le cL\cdot3t=\frac14(2-\rho)L$, while, by $\log d\ge L$ and the
choice of $K$,
\[
3\log a-\log N+2\log d\ge(2-\rho)\log d+2\log2-3t\ge(2-\rho)L+2\log2-3t\ge\tfrac14(2-\rho)L .
\]
The claim gives $\Pal(c,\varepsilon,0)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:equivalence}]
(C1) implies (C2): take $\tau=0$ for every $\varepsilon$. (C2) implies (C3): if $c>0$ and $\Pp(c)$
holds, \cref{thm:extraction}(a) gives $\alpha>0$ such that $\RSd N{\delta}(\alpha)$ holds for all
large $N$ with $\delta=ce^{-8/c}/256>0$. (C3) implies (C4): by \cref{lem:averages}(a),
$\RS N(k,s)$ implies $\RSa N(k,s)$. (C4) implies (C1), with the stated constant $c$: this is
\cref{prop:reverse}. The three equivalences follow by going around the cycle
(C1)$\Rightarrow$(C2)$\Rightarrow$(C3)$\Rightarrow$(C4)$\Rightarrow$(C1).
\end{proof}

\subsection{Variants and consequences}\label{sec:graphlaws-variants}

By \cref{prop:palette}, clauses (i) to (iii) of \cref{def:palette} give $e_2=e_1$ and $e_4=e_3$.
Hence $\Pal(c,\varepsilon,\tau)$ holds if and only if it holds with clause (v) replaced by the
condition that all four errors of $(U,V,A,B)$ are at most $\varepsilon M$.

The construction of \cref{lem:one-graph} needs neither the vertex sets $\nset N$ nor that every
colour occurs on an edge.

\begin{corollary}\label{cor:decomposition-law}
Let $L,R$ be sets, let $(E,\chi)$ be an induced matching decomposition with $E\subseteq L\times R$
and $E\ne\emptyset$, let $\Gamma\subseteq\N$ be finite with $\chi(E)\subseteq\Gamma$, let $d\in\N$
and let $\theta\colon\Gamma\to\nset d$ be a bijection. On $\Omega=E\times\Ftwo^d$ let $\mu$ be the
constant $1/(\card E\,2^d)$, put $X(\omega)=x$, $Y(\omega)=y$, $Z(\omega)=\theta(\chi(x,y))$ and
$U(\omega)=u$ for $\omega=((x,y),u)$, and let $P_x$ and $Q_y$ be the sets of the colours
$\theta(\chi(e))$ of the edges $e\in E$ with first coordinate $x$ and with second coordinate $y$.
Then these data satisfy clauses (i) to (iii) of \cref{def:palette}, and if for some
$c,\varepsilon,\tau\in\R$ they satisfy clauses (iv) to (vi), then $\Pal(c,\varepsilon,\tau)$ holds.
\end{corollary}

\begin{proof}
The proof of clauses (i) to (iii) in \cref{lem:one-graph} uses only that $E$ is finite and
nonempty, that $(E,\chi)$ is an induced matching decomposition and that $\theta$ is injective, and
it applies verbatim. The last claim is \cref{def:palette}.
\end{proof}

\begin{corollary}\label{cor:padding}
Let $\Omega$ and $W_0$ be finite sets, $\mu$ a law on $\Omega$, $w$ a law on $W_0$ and $U,V,A,B$
maps on $\Omega$. On $\Omega\times W_0$ put $\mu'(\omega,t)=\mu(\omega)w(t)$ and
$F'(\omega,t)=(F(\omega),t)$ for $F=U,V,A,B$, and let $\Ent w$ be the entropy of the identity of
$W_0$ under $w$. Then $\mu'$ is a law, $\Delta(U',V',A',B')=\Delta(U,V,A,B)$, the error $e_i'$ of
$(U',V',A',B')$ under $\mu'$ equals the error $e_i$ of $(U,V,A,B)$ under $\mu$ for $i=1,2,3,4$,
and $\MI{U'}{V'}=\MI UV+\Ent w$. Consequently, for $c,\varepsilon\in\R$ and $M=\MI UV+\Ent w$,
the conditions $\MI{U'}{V'}>0$, $e_1',e_3'\le\varepsilon\MI{U'}{V'}$ and
$c\varepsilon\log(1/\varepsilon)\MI{U'}{V'}\le\Delta(U',V',A',B')$ hold if and only if $M>0$,
$e_1,e_3\le\varepsilon M$ and $c\varepsilon\log(1/\varepsilon)M\le\Delta(U,V,A,B)$.
\end{corollary}

\begin{proof}
The mass of a value $(s,t)$ of $F'$ under $\mu'$ is $p_F(s)w(t)$, and a tuple of maps $F'$ is a bijective
image of $(F,t)$ for the corresponding tuple $F$ of maps on $\Omega$. By \cref{lem:fibres}(d), (f)
every such entropy gains $\Ent w$, which cancels in every conditional mutual information and in
$\Delta$ and remains once in $\MI{U'}{V'}$. The second claim follows by substitution.
\end{proof}

\begin{proposition}\label{prop:repeated-colour}
Let $c,\varepsilon,\tau\in\R$ and suppose that $\Pal(c,\varepsilon,\tau)$ holds. Then there are
data as in \cref{def:palette} satisfying clauses (i) to (vi) together with
$\omega,\omega'\in\Omega$ such that $\mu(\omega)>0$, $\mu(\omega')>0$, $X(\omega)=X(\omega')$,
$Z(\omega)=Z(\omega')$, $Y(\omega)\ne Y(\omega')$ and
\[
p_{X,Y,Z}(X(\omega),Y(\omega),Z(\omega))\ne p_{X,Y,Z}(X(\omega'),Y(\omega'),Z(\omega')) .
\]
\end{proposition}

\begin{proof}
Take data for $\Pal(c,\varepsilon,\tau)$, put $\Omega'=\Omega\times\{0,1\}$,
$\mu'(\omega,t)=\mu(\omega)w(t)$ with $w(0)=1/3$, $w(1)=2/3$, $Y'(\omega,t)=(Y(\omega),t)$ and
$Q'_{(y,t)}=Q_y$, and keep $X,Z,U,P$. Maps of $\omega$ keep their masses and a value $(s,t)$ of $(F,t)$ has
the mass $p_F(s)w(t)$, so clauses (i) to (iii) hold. By \cref{lem:fibres}(d),(f), entropies of
maps containing $t$ gain $\eta(\tfrac13)+\eta(\tfrac23)$, which cancels in $\MI{Y'}Z$ and
$\MI X{Y'}$, and by \cref{prop:palette} $M$, $e_1$, $e_3$ and $\Delta$ are unchanged. For
$\mu(\omega_0)>0$ the points $(\omega_0,1)$ and $(\omega_0,0)$ have triple masses
$\tfrac23m\ne\tfrac13m$ with $m=p_{X,Y,Z}(X(\omega_0),Y(\omega_0),Z(\omega_0))\ge\mu(\omega_0)>0$.
\end{proof}

Without the numerical clauses the same splitting gives an explicit example. Let $d=1$,
$\Omega=\Ftwo^{\nset1}\times\{0,1\}$, $\mu(u,t)=w(t)/2$ with $w$ as above, $X=Z=0$,
$Y'(u,t)=(0,t)$, $U(u,t)=u$ and all palettes equal to $\{0\}$. Then $\mu$ is a law, $U$ is uniform
on $\Ftwo^{\nset1}$ and independent of $(X,Y',Z)$, $\{0\}\cap\{0\}=\{0\}$, and for every $u$ the
atoms $(u,1)$ and $(u,0)$ have positive mass and different values of $Y'$, while
$p_{X,Y',Z}(0,(0,1),0)=2/3$ and $p_{X,Y',Z}(0,(0,0),0)=1/3$.

\begin{corollary}\label{cor:obstruction}
Let $c>0$ and $d_c=ce^{-8/c}/256$. If $\Pp(c)$ holds, then there is $\alpha>0$ such that
$\Pz(c')$ holds for $c'=d_c/(3(1+2d_c)\log(2/\min(\alpha,1)))$.
\end{corollary}

\begin{proof}
\Cref{thm:extraction}(a) gives $\alpha>0$ and $N_0$ with $\RSd N{d_c}(\alpha)$ for $N\ge N_0$, so
$\RSad N{d_c}(\alpha)$ for these $N$ by \cref{lem:averages}(a), and \cref{prop:reverse} with
$\delta=d_c$ gives $\Pz(c')$.
\end{proof}

\needspace{10\baselineskip}
\begin{corollary}\label{cor:subsequences}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $\alpha,\delta>0$, and suppose that for every $N_0\in\N$ there is $N\ge N_0$ with
$\RSad N\delta(\alpha)$. Then there is $c>0$ with
\[
c=\frac{\delta}{2\log(2/\min(\alpha,1))\,(1/2+\delta)}
\]
such that for every $t>0$ there is $\varepsilon$ with $0<\varepsilon<t$ and $\Pal(c,\varepsilon,0)$.
\item Consider the following assertions.
(F1) There is $c>0$ such that for every $t>0$ there is $\varepsilon$ with $0<\varepsilon<t$ and
$\Pal(c,\varepsilon,0)$.
(F2) There is $c>0$ such that for every $t>0$ there are $\varepsilon$ with $0<\varepsilon<t$ and
$\tau\ge0$ with $\Pal(c,\varepsilon,\tau)$.
(F3) There are $\alpha,\delta>0$ such that for every $N_0\in\N$ there is $N\ge N_0$ with
$\RSd N\delta(\alpha)$.
(F4) The same as (F3) with $\RSad N\delta(\alpha)$.
Then (F1) and (F2) are equivalent, (F2) and (F3) are equivalent, and (F3) and (F4) are equivalent.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Put $a=\min(\alpha,1)$, $\ell=\log(2/a)$, which is the number $t$ of the claim in the proof of
\cref{prop:reverse}, and $p=1/2+\delta$; then $\ell\ge\log2$ and $c=\delta/(2\ell p)>0$. Let $t>0$,
put $D_0=2(4+2\ell/\log2+2\ell/(t\log2))+2$ and $L=\max(3\ell/\delta,\log D_0/p)+1$, and take
$N\ge\cl{e^L}$ with $\RSad N\delta(\alpha)$. Then $3\ell\le\delta\log N$ and $N^p\ge D_0$. Let
$d=\fl{N^p}$, so that $d\ge N^p/2\ge D_0/2$, hence $d\ge4$, $d\log2>2\ell$ and $td\log2>2\ell$,
and $p\log N-\log2\le\log d\le p\log N$. Put $\varepsilon=2\ell/(d\log2)$. Then
$0<\varepsilon<t$, $\varepsilon\le1$, $\varepsilon d\log2=2\ell$, and
$0\le\log(1/\varepsilon)\le\log d$ because $1/\varepsilon\le d$. \Cref{lem:averages}(c) gives
$(E',\chi)$ with $\card{\chi(E')}=d$ and $aNd\le\card{E'}$. Now
$c\varepsilon\log(1/\varepsilon)\,d\log2=2c\ell\log(1/\varepsilon)\le2c\ell p\log N=\delta\log N$,
while, using $2p-1=2\delta$ and $3\ell\le\delta\log N$,
\[
3\log a-\log N+2\log d\ge\log2-3\ell+2\delta\log N\ge\delta\log N ,
\]
and the claim gives $\Pal(c,\varepsilon,0)$.

(b) (F1) implies (F2): take $\tau=0$. (F2) implies (F3) with $\delta=ce^{-8/c}/128$ by
\cref{thm:extraction}(b). (F3) implies (F4) by \cref{lem:averages}(a). (F4) implies (F1) by (a).
Each equivalence follows by going around this cycle of implications.
\end{proof}

\section{Graph operations and weighted sampling}\label{sec:sampling}

This section transports, multiplies, copies and thins induced matching decompositions and builds
them from separated matchings (\cref{sec:calculus-graphs}), and then proves the weighted sampling
result (\cref{sec:sampling-arrays}) on which both extraction arguments end.

\subsection{Graph operations}\label{sec:calculus-graphs}

\begin{lemma}\label{lem:transport}
Let $L,R,L',R'$ be sets and $k,s,k',s'\in\R$.
\begin{enumerate}[label=(\alph*)]
\item If $\RSLR LR(k,s)$, $k'\le k$ and $s'\le s$, then $\RSLR LR(k',s')$.
\item If $g\colon L\to L'$ and $h\colon R\to R'$ are injective and $\RSLR LR(k,s)$ holds, then
$\RSLR{L'}{R'}(k,s)$.
\item If $\RSLR LR(k,s)$ and $\RSLR{L'}{R'}(k',s')$ hold and $k'\ge0$, $s'\ge0$, then
$\RSLR{L\times L'}{R\times R'}(kk',ss')$.
\item If $L$ and $R$ are finite, $\RSLR LR(k,s)$ holds, $k\ge0$, $s\ge0$ and $r\in\N$, then
there are finite sets $L_r,R_r$ with $\card{L_r}=\card L^r$, $\card{R_r}=\card R^r$ and
$\RSLR{L_r}{R_r}(k^r,s^r)$.
\item If $\RSLR LR(k,s)$ holds and $t\in\N$, $t>0$, then
$\RSLR{\nset t\times L}{\nset t\times R}(k,ts)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $(E,\chi)$ witness $\RSLR LR(k,s)$, with $T=\chi(E)$ and classes $E_i$. For (a) the same
$(E,\chi)$ is a witness. For (b) put $\phi=g\times h$, take the edge set $\phi(E)$ and the
colouring that equals $\chi(e)$ at $\phi(e)$ and $0$ off $\phi(L\times R)$; since $\phi$ is
injective, the classes are the images of the $E_i$, with the same cardinalities and the same set of
colours, and both clauses of \cref{def:partition} are reflected by $g$ and $h$.

For (c) let $(E',\chi')$ witness $\RSLR{L'}{R'}(k',s')$, with $T'=\chi'(E')$ and classes $E'_j$, and
fix an injective pairing $\langle\cdot,\cdot\rangle\colon\N\times\N\to\N$. Take the edges
$((x,x'),(y,y'))$ with $(x,y)\in E$ and $(x',y')\in E'$, coloured
$\langle\chi(x,y),\chi'(x',y')\rangle$. The colour set has $\card T\card{T'}$ elements and the class
of $\langle i,j\rangle$ is in bijection with $E_i\times E'_j$; as $k'\ge0$ and $s'\ge0$, we have
$kk'\le\card Tk'\le\card T\card{T'}$ and $ss'\le\card{E_i}\card{E'_j}$. Two distinct edges of one
colour have components of equal colour in both factors and distinct components in at least one
factor, and these differ in both coordinates by clause (i) of that factor; so do the two edges. A corner with equal colours on its
two arms projects, by injectivity of the pairing, to a corner in each factor with equal colours on
its arms; in a factor the projected corner may be degenerate, with its two first vertices or its two
second vertices equal, and clause (ii) of \cref{def:partition} allows this. Clause (ii) in each
factor gives equality of both components of the colours.

For (d) we induct on $r$. For $r=0$ take one-point sets $L_0=R_0=\{*\}$ with the single edge
$(*,*)$ of colour $0$: there is one colour, its class has one edge, and
$\card L^0=\card R^0=k^0=s^0=1$. For the step apply (c) to the witness for $r$ and to $(E,\chi)$,
with $k,s\ge0$; this gives $\RSLR{L_r\times L}{R_r\times R}(k^{r+1},s^{r+1})$.

For (e) take the edges $((a,x),(a,y))$ with $a\in\nset t$ and $(x,y)\in E$, coloured $\chi(x,y)$.
Since $t>0$ the colour set is $T$, and the class of $i$ is in bijection with $\nset t\times E_i$, of
cardinality $t\card{E_i}\ge ts$. Two distinct edges of equal colour either lie in different copies,
and then differ in both coordinates since each edge carries one copy index at both endpoints, or
lie in one copy and differ in both coordinates by clause (i) of $E$; the three edges of a corner lie
in one copy and project to a corner of $E$ with the same colours.
\end{proof}

Extension by isolated vertices passes between the two kinds of graph statements. Let $N\in\N$ and
$k,s\in\R$. If $L$ and $R$ are finite sets with $\card L\le N$ and $\card R\le N$, then
$\RSLR LR(k,s)$ implies $\RS N(k,s)$, by \cref{lem:transport}(b) with injections of $L$ and $R$
into $\nset N$; and $\RS N(k,s)$ implies $\RSLR{\nset N}{\nset N}(k,s)$, the two statements having
the same clauses. Hence $\RSLR{\nset N}{\nset N}(k,s)$ and $\RS N(k,s)$ are equivalent, and $\RS N$
denotes either of them below.

\begin{lemma}\label{lem:averages}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For $N\in\N$ and $k,s\in\R$, $\RS N(k,s)$ implies $\RSa N(k,s)$.
\item Let $I$ be a set, $w\colon I\to\R$ and $d\in\N$. For every $n\in\N$ and every finite
$K\subseteq I$ with $\card K=n$ and $d\le n$ there is $D\subseteq K$ with $\card D=d$ and
\[
d\sum_{i\in K}w(i)\le n\sum_{i\in D}w(i) .
\]
\item Let $N,d\in\N$ with $d>0$, let $(E,\chi)$ be an induced matching partition on $\nset N$ with
$d\le\card{\chi(E)}$, and let $s\in\R$ with $s\card{\chi(E)}\le\card E$. Then there is
$E'\subseteq\nset N\times\nset N$ such that $(E',\chi)$ is an induced matching partition on
$\nset N$, $\card{\chi(E')}=d$ and $sd\le\card{E'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The same witness serves: $\card E=\sum_{i\in\chi(E)}\card{E_i}\ge s\card{\chi(E)}$.

(b) Let $D$ consist of $d$ elements of $K$ of largest weight, so that $w(j)\le w(i)$ for $j\in
K\setminus D$ and $i\in D$; the $d$ largest weights have average at least the mean. Indeed, for
$d=0$ both sides vanish, and for $d>0$ each of the $n-d$ weights outside $D$ is at most the average
of the weights in $D$, so $d\sum_{K\setminus D}w\le(n-d)\sum_Dw$, and adding $d\sum_Dw$ gives the
claim.

(c) Apply (b) to the weights $w(i)=\card{E_i}$ on $K=\chi(E)$ with $n=\card{\chi(E)}$: there is
$D\subseteq\chi(E)$ with $\card D=d$ and $d\card E\le\card{\chi(E)}\sum_{i\in D}\card{E_i}$. Let
$E'=\{e\in E:\chi(e)\in D\}$. Both clauses of \cref{def:partition} pass to subsets of $E$ with the
same colouring, $\chi(E')=D$ since every colour of $D$ occurs in $E$, and
$\card{E'}=\sum_{i\in D}\card{E_i}$. Hence $sd\card{\chi(E)}\le d\card E\le\card{E'}\card{\chi(E)}$,
and $\card{\chi(E)}\ge d>0$ gives $sd\le\card{E'}$.
\end{proof}

\begin{lemma}\label{lem:separation}
For sets $I,I'$, a set $M\subseteq I\times I'$ is a \emph{matching} if any two distinct elements of $M$ differ in both coordinates.
\begin{enumerate}[label=(\alph*)]
\item Let $I,I'$ be finite sets, $W\colon I\times I'\to\R$ nonnegative and $R_1\in\R$ with
$\sum_{j\in I'}W(i,j)\le R_1$ for every $i\in I$ and $\sum_{i\in I}W(i,j)\le R_1$ for every
$j\in I'$. Then there is a matching $M\subseteq I\times I'$ with $W(e)>0$ for every $e\in M$ and
\[
\sum_{e\in I\times I'}W(e)\le2R_1\card M .
\]
\item Let $I,I'$ be sets, $\Lambda$ a finite set, $M_l\subseteq I\times I'$ a finite matching for
every $l\in\Lambda$, and $\Phi\subseteq I\times\Lambda$, $\Psi\subseteq I'\times\Lambda$ relations
such that for every $l\in\Lambda$, every $(i,j)\in M_l$ and every $l'\in\Lambda$,
\[
\Phi(i,l')\ \text{and}\ \Psi(j,l')\quad\Longleftrightarrow\quad l'=l .
\]
Let $D\subseteq\Lambda$ and $s>0$ with $s\le\card{M_l}$ for every $l\in D$. Then
$\RSLR I{I'}(\card D,s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $M$ be a matching of maximal cardinality among the finitely many matchings all of whose
elements have $W>0$, and let $S_1,S_2$ be the sets of first and second coordinates of its elements,
so $\card{S_1},\card{S_2}\le\card M$. By maximality every $e$ with $W(e)>0$ has $e_1\in S_1$ or
$e_2\in S_2$, so $\sum_eW(e)$ is at most the sum of the rows in $S_1$ and the columns in $S_2$,
which is at most $(\card{S_1}+\card{S_2})R_1$. If $M\ne\emptyset$, then $R_1\ge W(e)>0$ for
$e\in M$ and the claim follows; if $M=\emptyset$, this bound is $0$.

(b) An edge lies in at most one $M_l$: if $e\in M_l\cap M_{l'}$, the hypothesis for $M_{l'}$ at
$l'$ gives $\Phi(e_1,l')$ and $\Psi(e_2,l')$, and the hypothesis for $M_l$ then gives $l'=l$.
Let $c\colon\Lambda\to\N$ be injective, $E=\bigcup_{l\in D}M_l$, and let $\chi(e)=c(l)$ for the
unique $l\in D$ with $e\in M_l$, and $\chi(e)=0$ for $e\notin E$. The class of $c(l)$ in $E$ is
$M_l$ for $l\in D$. Each $M_l$ with $l\in D$ is nonempty, as $\card{M_l}\ge s>0$, so
$\chi(E)=c(D)$ and $\card{\chi(E)}=\card D$. Clause (i) of \cref{def:partition}: two edges of
equal colour lie in the same $M_l$, a matching. Clause (ii): let
$(x,y)\in M_{l_0}$, $(x,y')\in M_{l_1}$, $(x',y)\in M_{l_2}$ with $l_0,l_1,l_2\in D$ and
$c(l_1)=c(l_2)$, so $l_1=l_2$. The hypothesis for $M_{l_1}$ at $(x,y')$ gives $\Phi(x,l_1)$, and
for $M_{l_1}=M_{l_2}$ at $(x',y)$ it gives $\Psi(y,l_1)$; the hypothesis for $M_{l_0}$ at $(x,y)$
then gives $l_1=l_0$, so $\chi(x,y)=\chi(x,y')$.
\end{proof}

\subsection{Weighted arrays}\label{sec:sampling-arrays}

The weighted sampling result, \cref{prop:sampling}, turns a family of weighted arrays $q_l$, one
for each colour $l$ of a finite set $\Lambda$, whose positive cells are separated by two relations,
into an induced matching decomposition on $m$ vertices per side with a positive proportion of the
colours and matchings of linear size. It is applied in
\cref{prop:colour-entropy} for palette parity laws and in \cref{prop:overlap} for general laws. The
vertices are two independent lists of $m$ labels, one drawn from each side of the arrays.

Let $\mathcal X$ be a finite set, $\pi\colon\mathcal X\to\R$ and $m\in\N$. The \emph{product weight}
of a list $x=(x_i)_{i\in\nset m}\in\mathcal X^{\nset m}$ is
$\pi^{\otimes m}(x)=\prod_{i\in\nset m}\pi(x_i)$, and sums over $x$ range over
$\mathcal X^{\nset m}$. Distributing the product gives, for all functions
$\varphi_i\colon\mathcal X\to\R$, $i\in\nset m$,
\begin{equation}\label{eq:product-weights}
\sum_x\pi^{\otimes m}(x)\prod_{i\in\nset m}\varphi_i(x_i)
=\prod_{i\in\nset m}\sum_{a\in\mathcal X}\pi(a)\varphi_i(a) .
\end{equation}
If $\sum_a\pi(a)=1$, then taking $\varphi_i=1$ except at one or two indices gives
$\sum_x\pi^{\otimes m}(x)=1$, $\sum_x\pi^{\otimes m}(x)\varphi(x_k)=\sum_a\pi(a)\varphi(a)$ for
$k\in\nset m$, and
$\sum_x\pi^{\otimes m}(x)\varphi(x_k)\psi(x_{k'})=\bigl(\sum_a\pi(a)\varphi(a)\bigr)\bigl(\sum_a\pi(a)\psi(a)\bigr)$
for $k,k'\in\nset m$ with $k\ne k'$ and all $\varphi,\psi\colon\mathcal X\to\R$.

\begin{lemma}\label{lem:secondmoment}
Let $\mathcal X$ be a finite set, $\pi\colon\mathcal X\to\R$ with $\pi\ge0$ and $\sum_a\pi(a)=1$,
and $m\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $f\colon\mathcal X\to\R$ satisfies $0\le f\le1$, then, with $\pi(f)=\sum_a\pi(a)f(a)$,
\[
\sum_x\pi^{\otimes m}(x)\Bigl(\sum_{j\in\nset m}f(x_j)\Bigr)^2\le m\,\pi(f)+m^2\pi(f)^2 .
\]
\item Let $\mathcal Y$ be a finite set and $\nu\colon\mathcal Y\to\R$, with $\nu\ge0$
and $\sum_b\nu(b)=1$; let $m>0$, let $w\colon\mathcal X\times\mathcal Y\to\R$
satisfy $0\le w\le1$, and let $D\in\R$ be such that $\sum_{b\in\mathcal Y}\nu(b)w(a,b)\le D/m$
for every $a$ with $\pi(a)>0$. Then for every $i\in\nset m$,
\[
\sum_{x\in\mathcal X^{\nset m}}\sum_{y\in\mathcal Y^{\nset m}}\pi^{\otimes m}(x)\,\nu^{\otimes m}(y)
\Bigl(\sum_{j\in\nset m}w(x_i,y_j)\Bigr)^2\le D+D^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Expanding the square gives the sum over $j,j'\in\nset m$ of
$\sum_x\pi^{\otimes m}(x)f(x_j)f(x_{j'})$. By \eqref{eq:product-weights} this is $\pi(f)^2$ for
$j\ne j'$, and for $j=j'$ it is at most $\sum_x\pi^{\otimes m}(x)f(x_j)=\pi(f)$, since $f^2\le f$
and $\pi^{\otimes m}\ge0$. Summing over the $m$ diagonal and the $m^2-m$ other pairs gives the
bound, as $\pi(f)^2\ge0$.

(b) We condition on the sampled row. Let $\sigma(a)=\sum_b\nu(b)w(a,b)$. For fixed $x$, part (a)
for $\nu$ and the function $w(x_i,\cdot)$ bounds the inner sum over $y$ by
$g(x_i)=m\sigma(x_i)+m^2\sigma(x_i)^2$, so the left side is at most
$\sum_x\pi^{\otimes m}(x)g(x_i)=\sum_a\pi(a)g(a)$ by \eqref{eq:product-weights}. If $\pi(a)>0$,
then $0\le m\sigma(a)\le D$, so $g(a)\le D+D^2$; since $\sum_a\pi(a)=1$, the sum is at most
$D+D^2$.
\end{proof}

\begin{proposition}[Weighted sampling]\label{prop:sampling}
Let $\mathcal X,\mathcal Y,\Lambda$ be finite sets, and let $\pi\colon\mathcal X\to\R$ and
$\nu\colon\mathcal Y\to\R$ be nonnegative with $\sum_a\pi(a)=\sum_b\nu(b)=1$. Let
$\Phi\subseteq\mathcal X\times\Lambda$ and $\Psi\subseteq\mathcal Y\times\Lambda$ be relations,
let $\beta,C,K\in\R$ with $\beta>0$ and $K\ge1$, and let
$q_l\colon\mathcal X\times\mathcal Y\to\R$, $l\in\Lambda$, be nonnegative functions such that for
all $l\in\Lambda$, $a\in\mathcal X$ and $b\in\mathcal Y$
\[
\beta\le\sum_{a',b'}q_l(a',b'),\qquad
\sum_{b'}q_l(a,b')\le e^C\pi(a),\qquad
\sum_{a'}q_l(a',b)\le e^C\nu(b),\qquad
q_l(a,b)\le K\pi(a)\nu(b),
\]
and such that whenever $q_l(a,b)>0$, for every $l'\in\Lambda$,
\[
\Phi(a,l')\ \text{and}\ \Psi(b,l')\quad\Longleftrightarrow\quad l'=l .
\]
Let $m=\cl K$ and
\[
\fs(\beta,C)=\frac{\beta^2}{16(e^C+e^{2C})} .
\]
Then $\RS m\bigl(\fs(\beta,C)\card\Lambda/2,\ \fs(\beta,C)\,m/2\bigr)$.
\end{proposition}

\begin{proof}
Since $K\ge1$, $m\ge K\ge1$. Put $\theta=e^C+e^{2C}$, $R_1=4\theta/\beta$ and
$f=\fs(\beta,C)=\beta/(4R_1)$, all positive.

By the fourth bound, $q_l(a,b)=0$ whenever $\pi(a)\nu(b)=0$. Let
$w_l(a,b)=q_l(a,b)/(m\pi(a)\nu(b))$ if $\pi(a)\nu(b)>0$ and $w_l(a,b)=0$ otherwise. Then
$\pi(a)\nu(b)w_l(a,b)=q_l(a,b)/m$ for all $a,b$; $0\le w_l\le1$, since $K\le m$; $w_l(a,b)>0$ implies
$q_l(a,b)>0$; and by the second and third bounds $\sum_b\nu(b)w_l(a,b)\le e^C/m$ for $\pi(a)>0$ and
$\sum_a\pi(a)w_l(a,b)\le e^C/m$ for $\nu(b)>0$.

For $G\colon\mathcal X^{\nset m}\times\mathcal Y^{\nset m}\to\R$ put
$\E G=\sum_x\sum_y\pi^{\otimes m}(x)\nu^{\otimes m}(y)G(x,y)$. This is linear and monotone in $G$,
and $\E c=c$ for constants by \eqref{eq:product-weights}. The sets $\mathcal X,\mathcal Y$ are
nonempty, so a pair of lists maximising $G$ exists, and it satisfies $G(x,y)\ge\E G$. By
\eqref{eq:product-weights}, $\E w_l(x_i,y_j)=\sum_{a,b}\pi(a)\nu(b)w_l(a,b)=\frac1m\sum_{a,b}q_l(a,b)$
for all $i,j\in\nset m$.

For lists $x,y$ let $\rho_l(i)=\sum_jw_l(x_i,y_j)$ and
$\kappa_l(j)=\sum_iw_l(x_i,y_j)$, and let $W_l(i,j)=w_l(x_i,y_j)$ if $\rho_l(i)\le R_1$ and
$\kappa_l(j)\le R_1$, and $W_l(i,j)=0$ otherwise. Then $0\le W_l(i,j)\le w_l(x_i,y_j)$, every row
and column sum of $W_l$ is at most $R_1$, and $W_l(i,j)>0$ implies $q_l(x_i,y_j)>0$. A cell removed
lies in a row with $\rho_l(i)>R_1$ or a column with $\kappa_l(j)>R_1$, so the removed mass is at
most $\sum_i\rho_l(i)\ind{\rho_l(i)>R_1}+\sum_j\kappa_l(j)\ind{\kappa_l(j)>R_1}$, and
$r\ind{r>R_1}\le r^2/R_1$ for $r\ge0$; hence
\[
\sum_{i,j}w_l(x_i,y_j)-\sum_{i,j}W_l(i,j)\le\frac1{R_1}\Bigl(\sum_i\rho_l(i)^2+\sum_j\kappa_l(j)^2\Bigr).
\]
\Cref{lem:secondmoment}(b) with $D=e^C$, applied to $w_l$ and, with the two lists exchanged, to
the transposed array, gives $\E\rho_l(i)^2\le\theta$ and $\E\kappa_l(j)^2\le\theta$. With
$\E\sum_{i,j}w_l(x_i,y_j)=m\sum_{a,b}q_l(a,b)\ge m\beta$ we obtain
\[
\E\sum_{i,j}W_l(i,j)\ge m\beta-\frac{2m\theta}{R_1}=\frac{m\beta}2 .
\]
Let $F_l(x,y)=\frac1{2R_1}\sum_{i,j}W_l(i,j)$. The $m$ row sums of $W_l$ are at most $R_1$, so
$0\le F_l\le m$, and $\E F_l\ge m\beta/(4R_1)=fm$ for every $l\in\Lambda$.

Let $\Lambda'(x,y)=\{l\in\Lambda:F_l(x,y)\ge fm/2\}$. Pointwise
$\sum_lF_l\le m\card{\Lambda'}+fm\card\Lambda/2$, so $fm\card\Lambda\le m\E\card{\Lambda'}+fm\card\Lambda/2$
and $\E\card{\Lambda'}\ge f\card\Lambda/2$. Fix lists $x,y$ with $\card{\Lambda'(x,y)}\ge f\card\Lambda/2$.

For each $l$, \cref{lem:separation}(a) applied to $W_l$ on $\nset m\times\nset m$
gives a matching $M_l$ of cells with $W_l>0$ and $2R_1F_l(x,y)\le2R_1\card{M_l}$, so
$\card{M_l}\ge fm/2$ for $l\in\Lambda'(x,y)$. Let $\Phi'(i,l')$ hold if $\Phi(x_i,l')$, and
$\Psi'(j,l')$ if $\Psi(y_j,l')$. For $(i,j)\in M_l$ one has $q_l(x_i,y_j)>0$, so the separation
hypothesis says that $\Phi'(i,l')$ and $\Psi'(j,l')$ hold if and only if $l'=l$.
\Cref{lem:separation}(b) with $D=\Lambda'(x,y)$ and $s=fm/2>0$ gives
$\RSLR{\nset m}{\nset m}(\card{\Lambda'(x,y)},fm/2)$, and \cref{lem:transport}(a) with extension by isolated vertices
(\cref{sec:calculus-graphs}) gives the claim.
\end{proof}

\section{Palette extraction and passage between scales}\label{sec:extraction}

This section turns a palette parity law into induced matchings and proves \cref{thm:extraction}.
\Cref{sec:parity-dimension} shows that the numerical clauses of \cref{def:palette} bound the
endpoint informations $\MI XZ$ and $\MI YZ$ and force colour entropy of order $\log d$. \Cref{prop:colour-entropy}
extracts, for sufficiently large $d$, from a law of $(X,Y,Z)$ with the singleton property,
bounded endpoint informations and colour entropy $\Ent Z-\MI XY\ge\lambda\log d$, a graph on $m$
vertices per side with more than $m^{1/2}$ induced matchings of linear size, and
\cref{sec:extraction-scales} passes from the sizes $m$ so obtained to every large $N$.

As in \cref{sec:parity-masks}, $\Omega$ is a finite set and $\mu\colon\Omega\to\R$. For a finite
set $\Gamma$ of values of a map $Z$ we write $p_Z(\Gamma)=\sum_{t\in\Gamma}p_Z(t)$.

\subsection{How the error controls dimension}\label{sec:parity-dimension}

By \cref{prop:palette} the numerical clauses of a palette parity law are statements about the
triple $(X,Y,Z)$ and the palettes. For fixed $c>0$, nonnegative padding and sufficiently small
positive $\varepsilon$, they bound both endpoint informations by $2/c$, force colour entropy at
least a constant multiple of $\log d$, and give $\log d\le\log(1/\varepsilon)+\log(4/(c\log2))$
(\cref{prop:parameters}(b)). The danger is that $Z$ is nearly constant. Part (a) of
\cref{prop:parameters} controls the mass $p$ outside a largest atom and the term $p\log(1/p)$;
the entropy of $Z$ within the remaining colours is bounded separately in \cref{lem:smallprob}(b).

\begin{lemma}\label{lem:smallprob}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $p,s\in\R$ satisfy $0\le p\le e^{-s}$ and $s\ge1$, then $-p\log p\le se^{-s}$.
\item Let $\Omega$ be a finite set, $\mu$ a law on $\Omega$, $d\in\N$, $Z\colon\Omega\to\nset d$ and
$z_0\in\nset d$, and put $p=1-p_Z(z_0)$. Then
\[
\Ent Z\le-p\log p+p+p\log d .
\]
\item Let $\Omega$ be a finite set, $\mu$ a law on $\Omega$, $X\colon\Omega\to S$,
$Z\colon\Omega\to T$, and for every $x\in S$ let $F_x\subseteq T$ be a finite set, such that
$Z(\omega)\in F_{X(\omega)}$ for every $\omega$ with $\mu(\omega)>0$. Then
\[
\sum_{\omega\in\Omega}\mu(\omega)\Bigl(-\log\sum_{t\in F_{X(\omega)}}p_Z(t)\Bigr)\le\MI XZ .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $p=0$ the left side is $0\le se^{-s}$. For $p>0$ put $u=e^{-s}$; multiplying
$\log(u/p)\le u/p-1$ by $p$ gives $-p\log p\le u+(s-1)p\le su$, as $(s-1)(u-p)\ge0$.

(b) Write $q(z)=p_Z(z)$; then $\eta(q(z_0))\le1-q(z_0)=p$, and the terms with $z\ne z_0$ vanish
if $p=0$. If $p>0$, \cref{lem:logbounds}(a) on $\nset d$ with $w(z)=q(z)$ for $z\ne z_0$,
$w(z_0)=0$ and $g(z)=p/q(z)$, where $\sum_zw(z)=p$ and $w(z)g(z)=p$ if $z\ne z_0$ and $q(z)>0$ and
is zero otherwise, so that $0<\sum_zw(z)g(z)\le pd$, gives
$\sum_{z\ne z_0}\eta(q(z))=\sum_zw(z)\log g(z)-p\log p\le p\log d-p\log p$.

(c) Put $r(x)=\sum_{t\in F_x}p_Z(t)$. For $\mu(\omega)>0$ one has
$r(X(\omega))\ge p_Z(Z(\omega))>0$ by the hypothesis and \cref{lem:fibres}(a). We show
\[
\sum_\omega\mu(\omega)\frac{p_X(X)\,p_Z(Z)}{p_{X,Z}(X,Z)\,r(X)}\le1 .
\]
By the second identity of \cref{lem:fibres}(c) for the pair $(X,Z)$, the left side is the sum of
$p_X(x)p_Z(z)/r(x)$ over $(x,z)\in\supp(X,Z)$. Group the pairs by $x\in\supp X$. For fixed $x$,
every $z$ with $(x,z)\in\supp(X,Z)$ equals $Z(\omega)$ for some $\omega$ with $\mu(\omega)>0$ and
$X(\omega)=x$, so $z\in F_x$; the terms being nonnegative, the inner sum is at most
$\sum_{t\in F_x}p_X(x)p_Z(t)/r(x)=p_X(x)$. Summing over $x\in\supp X$ gives $1$ by
\cref{lem:fibres}(c). Now \cref{lem:logbounds}(f) with $a=p_{X,Z}(X,Z)r(X)$ and
$b=p_X(X)p_Z(Z)$, positive at every $\omega$ with $\mu(\omega)>0$, gives
$\sum_\omega\mu(\omega)\log(a/b)\ge0$. For $\mu(\omega)>0$,
$\log(a/b)=\log\bigl(p_{X,Z}(X,Z)/(p_X(X)p_Z(Z))\bigr)-\bigl(-\log r(X)\bigr)$, so by
\cref{lem:logbounds}(e) this inequality is
$\MI XZ-\sum_\omega\mu(\omega)\bigl(-\log r(X(\omega))\bigr)\ge0$.
\end{proof}

\begin{lemma}\label{lem:largest}\label{prop:parameters}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $\mu$ be a law on $\Omega$, $d\in\N$, let $S,T$ be sets, $X\colon\Omega\to S$,
$Y\colon\Omega\to T$, $Z\colon\Omega\to\nset d$, $P\colon S\to\{F:F\subseteq\nset d\}$ and
$Q\colon T\to\{F:F\subseteq\nset d\}$, and suppose $P_{X(\omega)}\cap Q_{Y(\omega)}=\{Z(\omega)\}$
for every $\omega$ with $\mu(\omega)>0$. Let $z_0\in\nset d$ satisfy $p_Z(z)\le p_Z(z_0)$ for every
$z\in\nset d$, and put $p=1-p_Z(z_0)$. Then
\[
p\le\MI XZ+\MI YZ\qquad\text{and}\qquad p\,(-\log p)\le\MI XZ+\MI YZ .
\]
\item Let $c>0$ and put
\[
\lambda=\frac{ce^{-8/c}}4,\qquad k=\log\frac4{c\log2}.
\]
There is $L_1>0$ with the following property. Let $\Omega$ be a finite set, $\mu$ a law on $\Omega$, $d\in\N$, let $S,T$
be sets, $X\colon\Omega\to S$, $Y\colon\Omega\to T$, $Z\colon\Omega\to\nset d$,
$P\colon S\to\{F:F\subseteq\nset d\}$ and $Q\colon T\to\{F:F\subseteq\nset d\}$, with
$P_{X(\omega)}\cap Q_{Y(\omega)}=\{Z(\omega)\}$ whenever $\mu(\omega)>0$, and let
$\varepsilon,\tau\in\R$ with $\varepsilon>0$, $L_1\le L=\log(1/\varepsilon)$ and $\tau\ge0$. Put
$M=d\log2-\Ent Z+\tau$ and suppose
\[
M>0,\qquad \MI XZ\le\varepsilon M,\qquad \MI YZ\le\varepsilon M,\qquad
c\varepsilon LM\le\Ent Z-\MI XZ-\MI YZ-\MI XY .
\]
Then
\[
\MI XZ\le\frac2c,\quad \MI YZ\le\frac2c,\quad 2\lambda L\le\log d\le L+k,\quad
\lambda\log d\le\Ent Z-\MI XY .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $S_0=\MI XZ+\MI YZ$, $a(\omega)=p_Z(P_{X(\omega)})$ and $b(\omega)=p_Z(Q_{Y(\omega)})$.
For $\mu(\omega)>0$ we have $Z(\omega)\in P_{X(\omega)}\cap Q_{Y(\omega)}$, hence
$0<p_Z(Z(\omega))\le a(\omega)\le1$ and likewise for $b(\omega)$. By \cref{lem:smallprob}(c),
applied to $(X,Z,P)$ and to $(Y,Z,Q)$,
$\sum_\omega\mu(\omega)\bigl(-\log a(\omega)-\log b(\omega)\bigr)\le S_0$.

First assertion. For $\mu(\omega)>0$, $\log t\le t-1$ gives
$2-a(\omega)-b(\omega)\le-\log a(\omega)-\log b(\omega)$, and by inclusion and exclusion
$a(\omega)+b(\omega)=p_Z(P_{X(\omega)}\cup Q_{Y(\omega)})+p_Z(Z(\omega))\le1+p_Z(Z(\omega))$. By the
expectation formula, $\sum_\omega\mu(\omega)p_Z(Z(\omega))=\sum_zp_Z(z)^2\le p_Z(z_0)=1-p$. Hence
$p=2-1-(1-p)\le\sum_\omega\mu(\omega)\bigl(2-a(\omega)-b(\omega)\bigr)\le S_0$.

Second assertion. Let $\mu(\omega)>0$. We claim
$(-\log p)\bigl(1-\ind{Z(\omega)=z_0}\bigr)\le-\log a(\omega)-\log b(\omega)$. If
$Z(\omega)=z_0$ the left side is $0$ and the right side is nonnegative. Otherwise
$z_0\notin\{Z(\omega)\}=P_{X(\omega)}\cap Q_{Y(\omega)}$, so $z_0$ is missing from one of the two
palettes, say from $P_{X(\omega)}$; then $0<a(\omega)\le1-p_Z(z_0)=p$, so
$-\log a(\omega)\ge-\log p$, while $-\log b(\omega)\ge0$. Integrating the claim against $\mu$, the
left side becomes $(-\log p)(1-p_Z(z_0))=p(-\log p)$, and the right side is at most $S_0$.

(b) We show that $L_1=\max(1,\abs k+2,8/c)$ has the property. Let the data be as stated, so that
$L\ge1$, $L\ge\abs k+2$ and $cL\ge8$, and put $E=\varepsilon M>0$ and $x=\log d$. By
\cref{lem:logbounds}(c),(g) the three mutual informations are nonnegative, and
$\Ent Z\le\log\card{\supp Z}\le\log d$, because $\supp Z$ is a nonempty subset of $\nset d$. The
last hypothesis therefore gives $0<cLE\le\Ent Z\le x$, and $d\ge1$.

Step 1: $x\le L+k$. If $d<4$, then $x<\log4<2\le L+k$. Let $d\ge4$. Then $x\le d\log2/2$, since
$\log t\le t\log2/2$ for real $t\ge4$ by $\log(t/4)\le t/4-1$ and $\log2>1/2$.
Hence $M\ge d\log2-x\ge d\log2/2$ and $cL\varepsilon\,d\log2/2\le cLE\le x$. Suppose $x>y=L+k$;
then $y\ge2$. For $1\le y\le x$ one has $e^yx/y\le e^x$, because $e^{x-y}\ge1+x-y$ and
$y(x-y+1)-x=(y-1)(x-y)\ge0$. Since $e^y=\varepsilon^{-1}\cdot4/(c\log2)$ and
$d=e^x\le2x/(cL\varepsilon\log2)=e^yx/(2L)$, we obtain $e^yx/y\le e^yx/(2L)$, that is
$2L\le y=L+k$, which contradicts $L\ge\abs k+2$.

Step 2: the endpoint bounds. By Step 1 and $k\le\abs k\le L-2$, $x\le2L$. Hence $cLE\le2L$, so
$E\le2/c$, and $\MI XZ,\MI YZ\le E\le2/c$.

Step 3: a lower bound for $E$. Since $d\ge1$ and $\sum_zp_Z(z)=1$, some $z_0\in\nset d$ maximises
$p_Z$, and $p_Z(z_0)\ge1/d>0$.
Put $p=1-p_Z(z_0)$, so $0\le p<1$. By \cref{lem:smallprob}(b),
$\Ent Z\le p(-\log p)+p+p\log d$. If $p=0$ this gives $\Ent Z\le0$, contrary to $\Ent Z>0$; hence
$0<p<1$ and $\ell=-\log p>0$. By (a) and the hypotheses on the endpoint informations, $p\le2E$
and $p\ell\le2E$. Therefore $cLE\le\Ent Z\le p\ell+p+px\le4E+px$, that is $(cL-4)E\le px$.
Multiplying $p\ell\le2E$ by $cL-4\ge0$ gives $p(cL-4)\ell\le2px$, and dividing by $p>0$,
$(cL-4)\ell\le2x\le4L$. Since $cL-4\ge cL/2$, this gives $\ell\le8/c$. Thus $p\ge e^{-8/c}$ and
$E\ge p/2\ge e^{-8/c}/2$.

Step 4: conclusion. Since $ce^{-8/c}/2=2\lambda$, Step 3 gives
$2\lambda L\le cLE\le\Ent Z-\MI XY$ and $2\lambda L\le cLE\le x$. With $x\le2L$ from Step 2,
$\lambda x\le2\lambda L\le\Ent Z-\MI XY$.
\end{proof}

\subsection{Typical triples}\label{sec:extraction-typical}

For maps $F,G$ on $\Omega$ and values $f,g$ we write
\[
j_{F,G}(f,g)=\log\frac{p_{F,G}(f,g)}{p_F(f)\,p_G(g)} .
\]

\begin{lemma}\label{lem:typical}
Let $S,T$ be sets, $d\in\N$, $X\colon\Omega\to S$, $Y\colon\Omega\to T$ and
$Z\colon\Omega\to\nset d$. For $D,h,C\in\R$ call $(x,y,z)\in S\times T\times\nset d$
\emph{$(D,h,C)$-typical} if
\[
-\log p_Z(z)\le2D,\qquad hD+\pos{j_{X,Y}(x,y)}\le-\log p_Z(z),\qquad
j_{X,Z}(x,z)\le C,\qquad j_{Y,Z}(y,z)\le C .
\]
Let $\mu$ be a law, and let $C_0,\lambda,D\in\R$ with $\lambda>0$, $C_0\ge0$, $D\ge1$,
$D\ge16/\lambda$ and $d=e^D$. Suppose $\MI XZ\le C_0$, $\MI YZ\le C_0$ and
$\lambda D\le\Ent Z-\MI XY$. Then, with $C_*=32(C_0+1)/\lambda$,
\[
\frac\lambda{16}\le\sum_{\omega\in\Omega}\mu(\omega)\,
\ind{(X(\omega),Y(\omega),Z(\omega))\text{ is }(D,\lambda/2,C_*)\text{-typical}} .
\]
\end{lemma}

\begin{proof}
We write $\Pr(\cdot)$ for $\sum_\omega\mu(\omega)\ind{\cdot}$ and $\E G=\sum_\omega\mu(\omega)G(\omega)$,
and put $\ell(\omega)=-\log p_Z(Z(\omega))$, $j(\omega)=j_{X,Y}(X(\omega),Y(\omega))$,
$a(\omega)=j_{X,Z}(X(\omega),Z(\omega))$ and $b(\omega)=j_{Y,Z}(Y(\omega),Z(\omega))$.

Step 1: the tail of $\ell$. We show $\E[\ell\,\ind{\ell>2D}]\le1$. By the expectation formula of
\cref{lem:fibres} this expectation is $\sum_{z\in\nset d}p_Z(z)(-\log p_Z(z))\ind{-\log p_Z(z)>2D}$.
A summand with $p_Z(z)=0$ vanishes. If $p_Z(z)>0$ and $-\log p_Z(z)>2D$, then $p_Z(z)\le e^{-2D}$, and
\cref{lem:smallprob}(a) with $s=2D\ge1$ bounds the summand by $2De^{-2D}$. Hence
the expectation is at most $d\cdot2De^{-2D}=2De^{-D}$. Finally
$e^D\ge1+D+D^2/2\ge2D$, since $1+D+D^2/2-2D=((D-1)^2+1)/2$, so $2De^{-D}\le1$.

Step 2: a large event. By \cref{lem:logbounds}(g), $\E\pos j\le\MI XY+1$, $\E\pos a\le\MI XZ+1\le C_0+1$
and $\E\pos b\le C_0+1$. By \cref{lem:fibres}(d), $\E\ell=\Ent Z$. Put
$F=\ell\,\ind{\ell\le2D}-\pos j$. Then
\[
\E F=\E\ell-\E[\ell\,\ind{\ell>2D}]-\E\pos j\ge\Ent Z-1-\MI XY-1\ge\lambda D-2 .
\]
Since $F\le2D$ everywhere and $\lambda D/2\ge0$, pointwise
$F\le\lambda D/2+2D\,\ind{F\ge\lambda D/2}$, hence
$\E F\le\lambda D/2+2D\Pr(F\ge\lambda D/2)$. As $\lambda D/16\ge1$,
\[
2D\Pr(F\ge\lambda D/2)\ge\frac{\lambda D}2-2\ge\frac{\lambda D}2-\frac{\lambda D}8
=\frac{3\lambda D}8,
\]
so $\Pr(F\ge\lambda D/2)\ge3\lambda/16\ge\lambda/8$.

Step 3: the two information tests. Since $C_*>0$ and $\ind{a>C_*}\le\pos a/C_*$, Markov's inequality
gives $\Pr(a>C_*)\le(C_0+1)/C_*=\lambda/32$, and likewise $\Pr(b>C_*)\le\lambda/32$.

Step 4: conclusion. Let $F(\omega)\ge\lambda D/2$, $a(\omega)\le C_*$ and $b(\omega)\le C_*$. If
$\ell(\omega)>2D$, then $F(\omega)=-\pos{j(\omega)}\le0<\lambda D/2$, which is impossible; hence
$\ell(\omega)\le2D$, $F(\omega)=\ell(\omega)-\pos{j(\omega)}$, and the triple at $\omega$ is
$(D,\lambda/2,C_*)$-typical. Therefore
$\ind{F\ge\lambda D/2}\le\ind{\text{typical}}+\ind{a>C_*}+\ind{b>C_*}$ pointwise, and
\[
\Pr(\text{typical})\ge\frac\lambda8-\frac\lambda{32}-\frac\lambda{32}=\frac\lambda{16}. \qedhere
\]
\end{proof}

\subsection{The colour entropy criterion}\label{sec:extraction-criterion}

\begin{proposition}\label{prop:colour-entropy}
Let $C_0,\lambda\in\R$ with $C_0\ge0$ and $\lambda>0$. There exist $\alpha_0,D_0\in\R$ with
$\alpha_0>0$ such that the following holds. Let $\Omega$, $S$ and $T$ be finite sets, $d\in\N$,
$\mu$ a law on $\Omega$, $X\colon\Omega\to S$, $Y\colon\Omega\to T$, $Z\colon\Omega\to\nset d$,
$P\colon S\to\{F:F\subseteq\nset d\}$ and $Q\colon T\to\{F:F\subseteq\nset d\}$, with
$P_{X(\omega)}\cap Q_{Y(\omega)}=\{Z(\omega)\}$ whenever $\mu(\omega)>0$, and suppose
\[
\MI XZ\le C_0,\qquad\MI YZ\le C_0,\qquad\lambda\log d\le\Ent Z-\MI XY,\qquad D_0\le\log d .
\]
Then there is $m\in\N$ with
\[
\frac\lambda2\log d\le\log m\le4\log d+3\qquad\text{and}\qquad
\RS m\bigl(m^{1/2+\lambda/32},\alpha_0m\bigr).
\]
\end{proposition}

\begin{proof}
Constants. Put $C_*=32(C_0+1)/\lambda$, $\beta=\lambda/16$, $f_*=\fs(\beta/2,C_*)$ with $\fs$ as in
\cref{prop:sampling}, $p_*=1/2+\lambda/32$,
\[
L_1'=\frac{16}\lambda\Bigl(3p_*+\log\frac{16}\lambda+\log\frac{12}{f_*\beta}\Bigr),\qquad
D_0=\max\Bigl(1,\frac{16}\lambda,L_1'\Bigr),\qquad\alpha_0=\frac{f_*}2>0 .
\]
Let the data be as stated and put $D=\log d$. Then $D\ge1$, so $d>0$ (as $\log0=0$) and $d=e^D$.

Step 1: retained colours. By \cref{lem:typical} (with this $D$, $C_0$, $\lambda$), the typical
triples, meaning the $(D,\lambda/2,C_*)$-typical ones, have probability at least $\beta$. For
$z\in\nset d$ let
\[
g_z=\sum_{x\in S}\sum_{y\in T}p_{Z,X,Y}(z,x,y)\,\ind{(x,y,z)\text{ typical}} .
\]
By the expectation formula over the finite set $\nset d\times S\times T$, $\sum_zg_z\ge\beta$, and
$0\le g_z\le p_Z(z)$, since $\sum_{x,y}p_{Z,X,Y}(z,x,y)=p_Z(z)$ (\cref{lem:fibres}). Let
$\mathcal S$ be the set of $z$ with $g_z>0$ and $g_z\ge(\beta/2)p_Z(z)$. Every $z\notin\mathcal S$
has $g_z\le(\beta/2)p_Z(z)$, so
$\beta\le\sum_{z\in\mathcal S}g_z+\sum_{z\notin\mathcal S}g_z\le\sum_{z\in\mathcal S}p_Z(z)+\beta/2$,
that is $\sum_{z\in\mathcal S}p_Z(z)\ge\beta/2$. If $z\in\mathcal S$, then $g_z>0$ gives a typical
$(x,y,z)$ with $p_{Z,X,Y}(z,x,y)>0$, hence $p_Z(z)>0$, and the first two typicality tests give
\[
\frac\lambda2D\le-\log p_Z(z)\le2D .
\]

Step 2: one bin. For $z\in\mathcal S$ put $l_z=\fl{-\log p_Z(z)}\in\{0,1,\dots,\fl{2D}\}$. These are
$\fl{2D}+1$ values, so for some $l\in\N$ the set $\mathcal Z=\{z\in\mathcal S:l_z=l\}$ has
$\sum_{z\in\mathcal Z}p_Z(z)\ge(\beta/2)/(\fl{2D}+1)>0$. In particular $\mathcal Z$ is nonempty,
and for $z\in\mathcal Z$ the bounds of Step 1 give $l\le2D$ and $\lambda D/2<l+1$. Every
$z\in\mathcal Z$ has $l\le-\log p_Z(z)$, that is $p_Z(z)\le e^{-l}$, hence
\[
\card{\mathcal Z}\ge\frac{\beta/2}{\fl{2D}+1}\,e^l .
\]

The idea of the remaining steps is a comparison of two exponents. A colour of $\mathcal Z$ has
probability between $e^{-l-1}$ and $e^{-l}$, so $\mathcal Z$ supplies about $e^l$ colours. The
array of a colour $z$ is the conditional law of $(X,Y)$ given $Z=z$ on typical triples;
conditioning costs a factor $p_Z(z)^{-1}\le e^{l+1}$ against the product $p_Xp_Y$, and the
dependence of the endpoints costs another factor $e^{j_{X,Y}(x,y)}\le p_Z(z)^{-1}e^{-\lambda D/2}$ by
the second typicality test. Hence every cell of the array is at most $K$ times the product mass,
with
\[
\log K=2(l+1)-\frac\lambda2D ,
\]
and the sampled graph has about $K$ vertices per side. Without the surplus $\lambda D/2$ the
number $e^l$ of colours would be only about $K^{1/2}$; the surplus lowers $\log K$ by
$\lambda D/2$, and Step~4 shows that then $\alpha_0\card{\mathcal Z}\ge m^{1/2+\lambda/32}$ for
$m=\cl K$.

Step 3: the weighted arrays. Put $K=\exp(2(l+1)-\lambda D/2)$; then $K\ge1$ since $l+1>\lambda D/2$.
For $z\in\mathcal Z$, $x\in S$ and $y\in T$ let
\[
q_z(x,y)=\frac{p_{Z,X,Y}(z,x,y)\,\ind{(x,y,z)\text{ typical}}}{p_Z(z)}\ge0 .
\]
We verify the hypotheses of \cref{prop:sampling} for the laws $p_X$ on $S$ and $p_Y$ on $T$ (they are laws by \cref{lem:fibres}), the
index set $\mathcal Z$, the numbers $\beta/2$, $C_*$, $K$, and the predicates
$\Phi(x,z)\colon z\in P_x$ and $\Psi(y,z)\colon z\in Q_y$.
\begin{enumerate}[label=(\roman*)]
\item $\sum_{x,y}q_z(x,y)=g_z/p_Z(z)\ge\beta/2$, since $z\in\mathcal S$.
\item $\sum_yq_z(x,y)\le e^{C_*}p_X(x)$. If $j_{X,Z}(x,z)>C_*$, no triple $(x,y,z)$ is typical
and the sum is $0$. Otherwise the sum is at most $\sum_yp_{Z,X,Y}(z,x,y)/p_Z(z)=p_{X,Z}(x,z)/p_Z(z)$,
and $p_{X,Z}(x,z)\le e^{C_*}p_X(x)p_Z(z)$: this is trivial if $p_{X,Z}(x,z)=0$, and otherwise
$p_X(x)>0$ and it is the exponential of $j_{X,Z}(x,z)\le C_*$.
\item $\sum_xq_z(x,y)\le e^{C_*}p_Y(y)$, in the same way with $j_{Y,Z}$.
\item $q_z(x,y)\le Kp_X(x)p_Y(y)$. This is trivial unless $(x,y,z)$ is typical and
$p_{Z,X,Y}(z,x,y)>0$. Then $p_{X,Y}(x,y)\ge p_{Z,X,Y}(z,x,y)>0$, so $p_X(x),p_Y(y)>0$, and the second
typicality test gives $j_{X,Y}(x,y)\le-\log p_Z(z)-\lambda D/2$. With $-\log p_Z(z)<l+1$,
\[
p_{Z,X,Y}(z,x,y)\le p_{X,Y}(x,y)\le e^{-\log p_Z(z)-\lambda D/2}p_X(x)p_Y(y)
\le e^{2(l+1)-\lambda D/2}\,e^{\log p_Z(z)}\,p_X(x)p_Y(y),
\]
and $e^{\log p_Z(z)}=p_Z(z)$; dividing by $p_Z(z)$ gives the claim.
\item If $q_z(x,y)>0$, then for every $z'\in\mathcal Z$: $z'\in P_x$ and $z'\in Q_y$ if and only if
$z'=z$. Indeed $p_{Z,X,Y}(z,x,y)>0$ gives $\omega$ with $\mu(\omega)>0$ and
$(Z,X,Y)(\omega)=(z,x,y)$, so $P_x\cap Q_y=\{z\}$.
\end{enumerate}
\Cref{prop:sampling} gives, with $m=\cl K$,
$\RS m(f_*\card{\mathcal Z}/2,\ f_*m/2)$, that is $\RS m(f_*\card{\mathcal Z}/2,\ \alpha_0m)$.

Step 4: the parameters of the graph. We have $\log K=2(l+1)-\lambda D/2$ and $K\le m<K+1\le2K$, so
$\log K\le\log m\le\log2+\log K$, and $\log2<1$. Since $l+1>\lambda D/2$ and $l\le2D$,
\[
\frac\lambda2D<\log K\le\log m\le1+2(l+1)-\frac\lambda2D\le4D+3 .
\]
It remains to show $m^{p_*}\le\alpha_0\card{\mathcal Z}$, where $m^{p_*}=\exp(p_*\log m)$ as $m>0$.
First,
\[
p_*\log m\le p_*\Bigl(3+2l-\frac\lambda2D\Bigr)
=3p_*+l+\frac{\lambda l}{16}-\frac\lambda4D-\frac{\lambda^2}{64}D
\le3p_*+l-\frac\lambda8D,
\]
using $l\le2D$. Next, $\log D\le(\lambda/16)D+\log(16/\lambda)-1$, which is $\log t\le t-1$ at
$t=\lambda D/16$, and $(\lambda/16)D\ge(\lambda/16)L_1'=3p_*+\log(16/\lambda)+\log(12/(f_*\beta))$
since $D\ge D_0\ge L_1'$. Together,
\[
3p_*+\log D+\log\frac{12}{f_*\beta}\le\frac\lambda{16}D+\frac\lambda{16}D-1\le\frac\lambda8D,
\]
and therefore $p_*\log m\le l+\log(f_*\beta/12)-\log D$. Exponentiating,
\[
m^{p_*}\le\frac{f_*\beta}{12D}\,e^l=\frac{f_*}2\cdot\frac{\beta/2}{3D}\,e^l
\le\alpha_0\frac{\beta/2}{\fl{2D}+1}\,e^l\le\alpha_0\card{\mathcal Z},
\]
using $\fl{2D}+1\le2D+1\le3D$ and Step 2. By \cref{lem:transport}(a), Step 3
gives $\RS m(m^{p_*},\alpha_0m)$.
\end{proof}

\subsection{Passing between scales}\label{sec:extraction-scales}

\begin{proof}[Proof of \cref{thm:extraction}]
Let $c>0$ and put $\lambda=ce^{-8/c}/4$, $a=\lambda^2$ and $\delta_0=\lambda/32$; then
$d_c=\delta_0/2$ and $2d_c=\delta_0$.

Step 1: one scale. We show that there exist $\alpha_0,L_2\in\R$ with $\alpha_0>0$ such that for all
$\varepsilon,\tau\in\R$ with $\varepsilon>0$, $L_2\le\log(1/\varepsilon)$, $\tau\ge0$ and
$\Pal(c,\varepsilon,\tau)$ there is $n\in\N$ with
\[
a\log(1/\varepsilon)\le\log n\le5\log(1/\varepsilon)\qquad\text{and}\qquad
\RS n\bigl(n^{1/2+\delta_0},\alpha_0n\bigr).
\]
Let $L_1$ be given by \cref{prop:parameters}(b) and $k=\log(4/(c\log2))$, let $\alpha_0$ and
$D_0$ be given by \cref{prop:colour-entropy} with $C_0=2/c$ and $\lambda$ as above, and put
$L_2=\max(L_1,\abs{D_0}/(2\lambda),4\abs k+3)$. Let $\varepsilon,\tau$ be as stated,
$L=\log(1/\varepsilon)$, and take a palette parity law $(\Omega,\mu,d,S,T,X,Y,Z,U,P,Q)$ for
$(c,\varepsilon,\tau)$. By \cref{prop:palette}, $M=d\log2-\Ent Z+\tau$, $e_1=\MI XZ$,
$e_3=\MI YZ$ and $\Delta=\Ent Z-\MI XZ-\MI YZ-\MI XY$, so clauses (iv) to (vi) of
\cref{def:palette} are the hypotheses of \cref{prop:parameters}(b), which gives
$\MI XZ,\MI YZ\le2/c$, $2\lambda L\le\log d\le L+k$ and $\lambda\log d\le\Ent Z-\MI XY$. The sets
$S,T$ need not be finite; we replace $X$ and $Y$ by their image factorisations and restrict $P$
and $Q$ to the images, which changes no information quantity and keeps the singleton condition
(\cref{lem:fibres}(f),(h)). As $D_0\le\abs{D_0}\le2\lambda L\le\log d$,
\cref{prop:colour-entropy} gives $n\in\N$ with $\RS n(n^{1/2+\lambda/32},\alpha_0n)$ and
\[
\log n\ge\frac\lambda2\log d\ge\lambda^2L=aL,\qquad
\log n\le4\log d+3\le4L+4\abs k+3\le5L .
\]

Step 2: part (b). Take $\alpha=\alpha_0$. Given $N_0$, put $M'=\max(L_2,\log(N_0+2)/a)+1$ and apply the hypothesis with
$t=e^{-M'}$: there are $\varepsilon\in(0,e^{-M'})$ and $\tau\ge0$ with $\Pal(c,\varepsilon,\tau)$.
Then $\log(1/\varepsilon)>M'\ge L_2$, and Step 1 gives $n$ with $\RS n(n^{1/2+\delta_0},\alpha_0n)$
and $\log n\ge aM'\ge\log(N_0+2)>0$. Hence $n\ge N_0+2$, and $N=n$ satisfies (b),
since $1/2+2d_c=1/2+\delta_0$.

Step 3: part (a). Let $t_0>0$ be such that every $\varepsilon\in(0,t_0)$ admits $\tau\ge0$ with
$\Pal(c,\varepsilon,\tau)$. Put $\alpha_1=\min(\alpha_0,1)$ and
\[
r=\Bigl\lceil\max\Bigl(5,\frac{5(1+2\delta_0)}{\delta_0}\Bigr)\Bigr\rceil,\qquad
q=\Bigl\lceil\frac ra\Bigr\rceil,\qquad
T_0=\max\bigl(L_2,\log(1/t_0),0\bigr)+1,
\]
and take $\alpha=\alpha_1^q/2>0$ and $N_0=\cl{e^{rT_0}}$. Let $N\ge N_0$ and $T=\log N/r$; then
$T\ge T_0$, so $T\ge L_2$, $T>\log(1/t_0)$ and $T>0$. With $\varepsilon=e^{-T}<t_0$ some $\tau\ge0$
gives $\Pal(c,\varepsilon,\tau)$, and Step 1 gives $n\in\N$ with $aT\le\log n\le5T$ and
$\RS n(n^{1/2+\delta_0},\alpha_0n)$; in particular $n>1$.

Let $s=\fl{\log N/\log n}$. Since $\log N/\log n\ge rT/(5T)\ge1$, $s\ge1$; further
$s\log n\le\log N<(s+1)\log n$, so $n^s\le N$, and $s\,aT\le s\log n\le rT$ gives $s\le q$. Let
$t=\fl{N/n^s}$; then $t\ge1$, $tn^s\le N$, and $tn^s\ge N/2$ because $\fl x\ge x/2$ for $x\ge1$.
By \cref{lem:transport}(a), $\RS n(n^{1/2+\delta_0},\alpha_1n)$; \cref{lem:transport}(d) gives
sides of size $n^s$ with $\bigl((n^{1/2+\delta_0})^s,(\alpha_1n)^s\bigr)$, and
\cref{lem:transport}(e) gives sides of size $tn^s\le N$ with
$\bigl((n^{1/2+\delta_0})^s,t(\alpha_1n)^s\bigr)$. By extension by isolated vertices
(\cref{sec:calculus-graphs}) it suffices to show
\[
N^{1/2+\delta_0/2}\le(n^{1/2+\delta_0})^s\qquad\text{and}\qquad\frac{\alpha_1^q}2N\le t(\alpha_1n)^s .
\]
For the first, $s\log n\ge\log N-\log n$, $\log n\le5\log N/r$ and $5(1/2+\delta_0)/r\le\delta_0/2$
give $(1/2+\delta_0)s\log n\ge(1/2+\delta_0)\log N-(\delta_0/2)\log N$. For the second,
$\alpha_1\le1$ and $s\le q$ give $(\alpha_1^q/2)N\le\alpha_1^s\,tn^s=t(\alpha_1n)^s$. Since
$\delta_0/2=d_c$, this proves $\RSd N{d_c}(\alpha)$.
\end{proof}

\section{Information densities for general laws}\label{sec:densities}

This section proves the estimates on information densities that \cref{sec:selection} uses.

Throughout, $\Omega$ is a finite set and $\mu\colon\Omega\to\R$. For $g\colon\Omega\to\R$ we write
$\E[g]=\sum_{\omega\in\Omega}\mu(\omega)g(\omega)$; inside $\E[\,\cdot\,]$ maps on $\Omega$ are
evaluated at $\omega$, so that for instance $\E[\phi(F,G)]=\sum_\omega\mu(\omega)\phi(F(\omega),G(\omega))$.
For a condition $\mathcal C$ on $\omega$ we write $\Pr[\mathcal C]=\E[\ind{\mathcal C}]$. The tuple
$(U,V,A,B)$ is the map $\omega\mapsto(U(\omega),(V(\omega),(A(\omega),B(\omega))))$, and
$p_{U,V,A,B}(u,v,a,b)$ is its mass at $(u,(v,(a,b)))$. From \cref{def:densities} on,
$S_1,S_2,S_3,S_4$ are sets, $U\colon\Omega\to S_1$, $V\colon\Omega\to S_2$, $A\colon\Omega\to S_3$
and $B\colon\Omega\to S_4$, and $\Delta$ and $e_1,\dots,e_4$ are those of $(U,V,A,B)$
(\cref{sec:defs-notation}).

\subsection{Conditional densities}\label{sec:densities-tails}

\begin{definition}\label{def:densities}\label{def:posterior}\label{def:joint-ratio}
Let $T_1,T_2,T_3$ be sets and $F_j\colon\Omega\to T_j$ for $j=1,2,3$. For $x_j\in T_j$ the
\emph{conditional information density} and the \emph{conditional self-information} are
\[
i_{F_1;F_2\mid F_3}(x_1,x_2,x_3)=\log\frac{p_{F_1,F_2,F_3}(x_1,x_2,x_3)\,p_{F_3}(x_3)}
{p_{F_1,F_3}(x_1,x_3)\,p_{F_2,F_3}(x_2,x_3)},\qquad
S_{F_1\mid F_2}(x_1,x_2)=-\log\cp{F_1}{F_2}(x_1\mid x_2).
\]
For $u\in S_1$, $v\in S_2$, $a\in S_3$ and $b\in S_4$ the \emph{joint log ratio} is
\[
W(u,v,a,b)=\log\frac{p_{U,V,A,B}(u,v,a,b)\,p_V(v)\,p_V(v)}{p_{U,V}(u,v)\,p_{A,V}(a,v)\,p_{B,V}(b,v)} .
\]
If $S_1$ is finite, put
\[
q_u(a,b)=\frac{p_{A,U}(a,u)\,p_{B,U}(b,u)}{p_U(u)},\qquad
Q(a,b)=\sum_{u'\in S_1}q_{u'}(a,b),\qquad
\sigma_{ab}(u)=\frac{q_u(a,b)}{Q(a,b)},
\]
and define the \emph{posterior log ratio}
\[
P(u,v,a,b)=\log\frac{p_{A,U}(a,u)\,p_{B,U}(b,u)\,p_V(v)}{p_U(u)\,Q(a,b)\,p_{U,V}(u,v)} .
\]
\end{definition}

All divisions and logarithms here follow the conventions of \cref{sec:defs}. The numbers
$q_u(a,b)$ combine the masses of $a$ and of $b$ together with $u$ as if $A$ and $B$ were
conditionally independent given $U$, and $\sigma_{ab}$ normalises them over the candidates $u$; we
call $\sigma_{ab}$ the \emph{posterior}. \Cref{prop:posterior} bounds $P$ above by $S_{U\mid V}$ and its mean below by $\Delta+e_1+e_3$, so
that a linear deficit makes $P$ large with positive probability (\cref{lem:support}(c)); in
\cref{sec:selection-slice} a large value of $P$ bounds the weight of every competing candidate by
a multiple of its posterior weight.

\begin{lemma}\label{lem:tails}
Let $T_1,T_2,T_3$ be sets, $F_j\colon\Omega\to T_j$, and write $i=i_{F_1;F_2\mid F_3}(F_1,F_2,F_3)$
and $I=\CMI{F_1}{F_2}{F_3}$.
\begin{enumerate}[label=(\alph*)]
\item If $\mu(\omega)\ge0$ for every $\omega$, then $\E[i]=I$,
$\E[S_{F_1\mid F_2}(F_1,F_2)]=\CEnt{F_1}{F_2}$, and $S_{F_1\mid F_2}(x_1,x_2)\ge0$ for all
$x_1\in T_1$ and $x_2\in T_2$.
\item If $\mu$ is a law and $T_1,T_2,T_3$ are finite, then
\[
\E[\pos{-i}]\le1,\qquad \E[\pos{i}]\le I+1,
\]
and for every $r>0$
\[
\Pr[r<i]\le\frac{I+1}r,\qquad \Pr[r<-i]\le\frac1r .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The identity $\E[i]=I$ is the second formula of \cref{lem:logbounds}(e). If $\mu(\omega)>0$,
the masses $p_{F_1,F_2}(F_1(\omega),F_2(\omega))$ and $p_{F_2}(F_2(\omega))$ are positive
(\cref{lem:fibres}(a)), so $S_{F_1\mid F_2}(F_1,F_2)=\log p_{F_2}(F_2)-\log p_{F_1,F_2}(F_1,F_2)$
at $\omega$, and \cref{lem:fibres}(d) gives $\E[S_{F_1\mid F_2}(F_1,F_2)]=\Ent{F_1,F_2}-\Ent{F_2}$.
For the sign, $0\le p_{F_1,F_2}(x_1,x_2)\le p_{F_2}(x_2)$ by \cref{lem:fibres}(b), so
$\cp{F_1}{F_2}(x_1\mid x_2)\in[0,1]$ and its logarithm is at most $0$.

(b) We first bound log likelihood ratios once. Let $F$ be a map from $\Omega$ into a finite set
$T$ and $\phi\colon T\to\R$ with $\phi\ge0$ and $\sum_T\phi\le1$. Since $\pos{\log x}\le x$ for
$x\ge0$ (by $\log x\le x-1$ for $x>0$ and $\log0=0$), the formula of \cref{lem:fibres}(c) for the
mean of a test divided by the mass of its fibre gives
\[
\E\Bigl[\pos{\log\frac{\phi(F)}{p_F(F)}}\Bigr]\le\E\Bigl[\frac{\phi(F)}{p_F(F)}\Bigr]
=\sum_{f\in\supp F}\phi(f)\le1 .
\]
Now let $F=(F_1,F_2,F_3)$ and $\phi(x_1,x_2,x_3)=p_{F_1,F_3}(x_1,x_3)\,p_{F_2,F_3}(x_2,x_3)/p_{F_3}(x_3)$.
Masses outside the positive image vanish (\cref{lem:fibres}(a)), so \cref{lem:fibres}(e) gives
$\sum_{x_1}p_{F_1,F_3}(x_1,x_3)=\sum_{x_2}p_{F_2,F_3}(x_2,x_3)=p_{F_3}(x_3)$; hence
$\sum_{x_1,x_2}\phi(x_1,x_2,x_3)=p_{F_3}(x_3)$, also when $p_{F_3}(x_3)=0$, and $\sum\phi=1$ by
\cref{lem:fibres}(c). For every $\omega$ one has $-i(\omega)=\log(\phi(F(\omega))/p_F(F(\omega)))$:
at a tuple of mass zero both logarithms are zero by the conventions of \cref{sec:defs}, and at a
tuple of positive mass all the marginal factors are positive. The bound above gives
$\E[\pos{-i}]\le1$, and since $\pos x=x+\pos{-x}$, (a) gives $\E[\pos i]\le I+1$. Finally, if
$\E[\pos g]\le m$ and $r>0$, the pointwise bound $\ind{r<g}\le\pos g/r$ and $\mu\ge0$ give
$\Pr[r<g]\le m/r$; apply this to $g=i$ and to $g=-i$.
\end{proof}

\subsection{The posterior log ratio}\label{sec:densities-posterior}

\begin{proposition}\label{prop:posterior}
Let $S_1$ be finite.
\begin{enumerate}[label=(\alph*)]
\item If $\mu(\omega)\ge0$ for every $\omega$, then $0\le Q(a,b)$ and $q_u(a,b)\le Q(a,b)$ for
all $u,a,b$, and for every $\omega$ with $\mu(\omega)>0$
\[
Q(A(\omega),B(\omega))>0\qquad\text{and}\qquad
P(U(\omega),V(\omega),A(\omega),B(\omega))\le S_{U\mid V}(U(\omega),V(\omega)).
\]
\item If $\mu$ is a law and $S_3$ and $S_4$ are finite, then
\[
\sum_{(a,b)\in S_3\times S_4}Q(a,b)=1,\qquad \E[\log Q(A,B)]\le-\Ent{A,B},\qquad
\Delta+e_1+e_3\le\E[P(U,V,A,B)] ,
\]
and more precisely
\[
\E[P(U,V,A,B)]=\Delta+e_1+e_3+\sum_{(a,b)\in S_3\times S_4}p_{A,B}(a,b)\log\frac{p_{A,B}(a,b)}{Q(a,b)} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Each $q_u(a,b)$ is a quotient of nonnegative masses, so $Q(a,b)\ge0$ is at least each of its
summands. Let $\mu(\omega)>0$ and $(u,v,a,b)=(U(\omega),V(\omega),A(\omega),B(\omega))$. The masses
$p_{A,U}(a,u)$, $p_{B,U}(b,u)$, $p_U(u)$, $p_V(v)$ and $p_{U,V}(u,v)$ are positive
(\cref{lem:fibres}(a)), so $Q(a,b)\ge q_u(a,b)>0$, and $q_u(a,b)\le Q(a,b)$ shows that the
argument of the logarithm in $P(u,v,a,b)$ is at most $p_V(v)/p_{U,V}(u,v)=1/\cp UV(u\mid v)$, both
being positive. Taking logarithms gives $P(u,v,a,b)\le S_{U\mid V}(u,v)$.

(b) By \cref{lem:fibres}(a), (e), $\sum_ap_{A,U}(a,u)=\sum_bp_{B,U}(b,u)=p_U(u)$, so
$\sum_{a,b}q_u(a,b)=p_U(u)$, also when $p_U(u)=0$, and $\sum_{a,b}Q(a,b)=\sum_up_U(u)=1$.
On atoms of positive mass $Q(A,B)$ and $p_{A,B}(A,B)$ are positive, and
$\log Q(A,B)=\log(Q(A,B)/p_{A,B}(A,B))+\log p_{A,B}(A,B)$. The second term has mean $-\Ent{A,B}$
(\cref{lem:fibres}(d)). By \cref{lem:logbounds}(b) and \cref{lem:fibres}(c), the first has mean at
most $\log\sum_{(a,b)\in\supp(A,B)}Q(a,b)$, the logarithm of a positive number at most
$\sum_{a,b}Q(a,b)=1$, hence at most $0$.

For the last two claims, on atoms of positive mass all six factors in $P(U,V,A,B)$ are positive, so
$P$ splits into $\log p_{A,U}(A,U)+\log p_{B,U}(B,U)+\log p_V(V)-\log p_U(U)-\log Q(A,B)-\log p_{U,V}(U,V)$.
By \cref{lem:fibres}(c), (d), $-\E[\log Q(A,B)]=\Ent{A,B}+D$ with
$D=\sum_{(a,b)}p_{A,B}(a,b)\log(p_{A,B}(a,b)/Q(a,b))$, and $D\ge0$ by the second claim. Taking
means with \cref{lem:fibres}(d),
\[
\E[P(U,V,A,B)]=\Ent U-\Ent V+\Ent{U,V}-\Ent{A,U}-\Ent{B,U}+\Ent{A,B}+D.
\]
Permuting the entries of a tuple does not change its entropy (\cref{lem:fibres}(f)). Expanding
$\Delta$, $e_1=\CMI UAV$ and $e_3=\CMI UBV$ by the definitions of \cref{sec:defs-notation},
\begin{align*}
\Delta&=\Ent U+\Ent V-\Ent{U,V}-\Ent{U,A}-\Ent{V,A}+\Ent{U,V,A}-\Ent{U,B}-\Ent{V,B}+\Ent{U,V,B}+\Ent{A,B},\\
e_1&=\Ent{U,V}+\Ent{A,V}-\Ent V-\Ent{U,A,V},\qquad
e_3=\Ent{U,V}+\Ent{B,V}-\Ent V-\Ent{U,B,V},
\end{align*}
and with $\Ent{A,V}=\Ent{V,A}$, $\Ent{B,V}=\Ent{V,B}$, $\Ent{U,A,V}=\Ent{U,V,A}$,
$\Ent{U,B,V}=\Ent{U,V,B}$, $\Ent{A,U}=\Ent{U,A}$ and $\Ent{B,U}=\Ent{U,B}$ the sum
$\Delta+e_1+e_3$ is the right side of the last display without $D$.
\end{proof}

\begin{lemma}\label{lem:joint-density}
Let $\mu$ be a law.
\begin{enumerate}[label=(\alph*)]
\item One has
\[
\begin{aligned}
\E[W(U,V,A,B)]&=\Ent{U,V}+\Ent{A,V}+\Ent{B,V}-2\Ent V-\Ent{U,V,A,B}\\
&=\CEnt UV+\CEnt VU-\Delta-e_2-e_4-\CEnt{(U,V)}{(A,B)}\le\CEnt UV+\CEnt VU-\Delta .
\end{aligned}
\]
\item If $S_1,S_2,S_3,S_4$ are finite, then $\E[\pos{-W(U,V,A,B)}]\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On atoms of positive mass the six masses in $W$ are positive, so $W$ splits into
$\log p_{U,V,A,B}(U,V,A,B)+2\log p_V(V)-\log p_{U,V}(U,V)-\log p_{A,V}(A,V)-\log p_{B,V}(B,V)$,
and \cref{lem:fibres}(d) gives the first equality. For the second, expand $\Delta$ as in the proof
of \cref{prop:posterior}, and use the definitions of \cref{sec:defs-notation} together with
$\Ent{V,U}=\Ent{U,V}$, $\Ent{A,U}=\Ent{U,A}$, $\Ent{B,U}=\Ent{U,B}$, $\Ent{A,V}=\Ent{V,A}$,
$\Ent{B,V}=\Ent{V,B}$, $\Ent{V,A,U}=\Ent{U,V,A}$ and $\Ent{V,B,U}=\Ent{U,V,B}$
(\cref{lem:fibres}(f)):
\begin{align*}
&\CEnt UV+\CEnt VU-\Delta-\E[W(U,V,A,B)]\\
&\quad=2\Ent{U,V}-2\Ent U+\Ent{U,A}+\Ent{U,B}-\Ent{U,V,A}-\Ent{U,V,B}-\Ent{A,B}+\Ent{U,V,A,B}\\
&\quad=e_2+e_4+\CEnt U{(V,A,B)}+\CEnt V{(A,B)},
\end{align*}
where $e_2=\Ent{U,V}+\Ent{U,A}-\Ent U-\Ent{U,V,A}$, $e_4=\Ent{U,V}+\Ent{U,B}-\Ent U-\Ent{U,V,B}$,
$\CEnt U{(V,A,B)}=\Ent{U,V,A,B}-\Ent{V,A,B}$ and $\CEnt V{(A,B)}=\Ent{V,A,B}-\Ent{A,B}$; the
last two terms sum to $\Ent{U,V,A,B}-\Ent{A,B}=\CEnt{(U,V)}{(A,B)}$ by \cref{lem:fibres}(f). The
four terms are nonnegative by \cref{lem:logbounds}(d), (g), which gives the inequality.

(b) Put $\psi(u,v,a,b)=p_{U,V}(u,v)\,p_{A,V}(a,v)\,p_{B,V}(b,v)/(p_V(v)\,p_V(v))\ge0$. As in the
proof of \cref{lem:tails}(b), $\sum_{a,b}\psi(u,v,a,b)=p_{U,V}(u,v)$, also when $p_V(v)=0$, since
then $0\le p_{U,V}(u,v)\le p_V(v)=0$; summing over $(u,v)$ gives $\sum\psi=1$. With $F=(U,V,A,B)$
one has $-W(F(\omega))=\log(\psi(F(\omega))/p_F(F(\omega)))$ for every $\omega$: at a tuple of mass
zero both logarithms are zero by the conventions of \cref{sec:defs}, and at a tuple of positive
mass all the marginal factors are positive. The bound for log likelihood ratios in the proof of
\cref{lem:tails}(b) gives the claim.
\end{proof}

\subsection{Conditional supports}\label{sec:densities-support}

\begin{lemma}\label{lem:support}
Let $\mu$ be a law and $K\in\R$, and suppose that for every $v\in S_2$
\[
\card{\{U(\omega):\omega\in\Omega,\ V(\omega)=v,\ \mu(\omega)>0\}}\le K .
\]
\begin{enumerate}[label=(\alph*)]
\item $\CEnt UV\le\log K$.
\item For every $s\ge1$,
\[
\E\bigl[S_{U\mid V}(U,V)\,\ind{s<S_{U\mid V}(U,V)}\bigr]\le K\,se^{-s} .
\]
\item If $S_1$ is finite, then for all $h\ge0$ and $s\ge1$
\[
\E[P(U,V,A,B)]\le h+s\Pr[h\le P(U,V,A,B)]+K\,se^{-s} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
We write $\supp(U\mid V)$ for the set $\{u\in S_1:p_{U,V}(u,V)>0\}$, which depends on
$\omega$ through $V$; at $\omega$ it is the set of the hypothesis at $v=V(\omega)$
(\cref{lem:fibres}(a)), so it has at most $K$ elements. On atoms of positive mass $p_{U,V}(U,V)$ and $p_V(V)$ are positive and
$e^{S_{U\mid V}(U,V)}=p_V(V)/p_{U,V}(U,V)$. By \cref{lem:fibres}(c),
$\E[e^{S_{U\mid V}(U,V)}]=\sum_{t\in\supp(U,V)}p_V(t_2)$; writing
$p_V(t_2)=\sum_\omega\mu(\omega)\ind{V(\omega)=t_2}$ and exchanging the sums,
\[
\E\bigl[e^{S_{U\mid V}(U,V)}\bigr]=\sum_\omega\mu(\omega)\,
\card{\{t\in\supp(U,V):t_2=V(\omega)\}}=\E\bigl[\card{\supp(U\mid V)}\bigr]\le K,
\]
since $t\mapsto t_1$ maps the set in the middle bijectively onto $\supp(U\mid V)$ at $\omega$
(\cref{lem:fibres}(a)).

(a) On atoms of positive mass $e^{S_{U\mid V}(U,V)}\ge1$, since $p_{U,V}(U,V)\le p_V(V)$, so its
mean is at least $1$. By \cref{lem:tails}(a) and \cref{lem:logbounds}(b),
$\CEnt UV=\E[\log e^{S_{U\mid V}(U,V)}]\le\log\E[e^{S_{U\mid V}(U,V)}]\le\log K$.

(b) Let $\mu(\omega)>0$ and $x=\cp UV(U(\omega)\mid V(\omega))>0$, so that
$S_{U\mid V}(U(\omega),V(\omega))=-\log x$. If $s<-\log x$, then $x<e^{-s}$ and
\cref{lem:smallprob}(a) gives $-\log x\le se^{-s}/x=se^{-s}e^{S_{U\mid V}(U(\omega),V(\omega))}$;
otherwise the integrand vanishes and the same bound holds. Taking means and using the display
above gives (b).

(c) Let $\mu(\omega)>0$, and write $P$ and $S$ for $P(U,V,A,B)$ and $S_{U\mid V}(U,V)$ at $\omega$.
Then $P\le S$ by \cref{prop:posterior}(a), $S\ge0$ by \cref{lem:tails}(a), and
$P\le h+s\,\ind{h\le P}+S\,\ind{s<S}$: if $P<h$ the right side is at least $h$; if $h\le P$ it is
at least $s\ge S$ when $S\le s$ and at least $S$ when $s<S$, and $S\ge P$. Taking means,
with $\sum_\omega\mu(\omega)=1$ and (b), gives (c).
\end{proof}

\begin{remark}\label{rem:dilution}
Let $\mu\colon\Omega\to\R$ and $p\in\R$. Let $\Omega^*=\Omega\cup\{\ast\}$ with a point
$\ast\notin\Omega$, and put $\mu_p(\ast)=1-p$ and $\mu_p(\omega)=p\mu(\omega)$ for $\omega\in\Omega$.
For a map $F$ on $\Omega$ let $F^*$ agree with $F$ on $\Omega$ and send $\ast$ to a new value.
The mass of $F^*$ under $\mu_p$ is $1-p$ at the new value and $p\,p_F(s)$ at $s$. If
$\mu$ is a law and $0\le p\le1$, then $\mu_p$ is a law and
$\Ent{F^*}=p\Ent F+\eta(p)+\eta(1-p)$; the same holds for pairs and triples of these maps. The
binary term $\eta(p)+\eta(1-p)$ therefore cancels in every conditional entropy and conditional
mutual information, while $J^*=pJ+\eta(p)+\eta(1-p)$ and
$\MI{A^*}{B^*}=p\MI AB+\eta(p)+\eta(1-p)$. Hence for $(U^*,V^*,A^*,B^*)$ under $\mu_p$ one has
$\Delta^*=p\Delta$, $e_i^*=pe_i$ for $i=1,2,3,4$, $\CEnt{U^*}{V^*}=p\CEnt UV$ and
$\CEnt{V^*}{U^*}=p\CEnt VU$. If $p>0$, then for every $v\in S_2$ the set
$\{U^*(o):o\in\Omega^*,\ V^*(o)=v,\ \mu_p(o)>0\}$ has as many elements as
$\{U(\omega):\omega\in\Omega,\ V(\omega)=v,\ \mu(\omega)>0\}$. Consequently, if $p>0$, $K\ge1$
and the hypothesis of \cref{lem:support} holds for $\mu$, $U$, $V$ and $K$, then for every value
$v'$ of $V^*$, the new value included, the set $\{U^*(o):o\in\Omega^*,\ V^*(o)=v',\ \mu_p(o)>0\}$
has at most $K$ elements; at the new value it is contained in $\{U^*(\ast)\}$.
\end{remark}

\subsection{Jointly typical quadruples}\label{sec:densities-typical}

\needspace{20\baselineskip}
\begin{proposition}\label{prop:joint-typical}\label{def:good}
Let $S_1,S_2,S_3,S_4$ be finite, let $\mu$ be a law and let $C,h,r,s_1,s_2,K,s,\beta\in\R$. A
quadruple $(u,v,a,b)\in S_1\times S_2\times S_3\times S_4$ is \emph{jointly typical} with
parameters $(h,r,s_1,s_2)$ if
\begin{enumerate}[label=(\roman*)]
\item $p_{U,V,A,B}(u,v,a,b)>0$ and $h\le P(u,v,a,b)$;
\item $-r\le i_{V;A\mid U}(v,a,u)\le r$, $-r\le i_{U;A\mid V}(u,a,v)\le r$,
$-r\le i_{V;B\mid U}(v,b,u)\le r$ and $-r\le i_{U;B\mid V}(u,b,v)\le r$;
\item $W(u,v,a,b)\le s_1$ and $S_{V\mid U}(v,u)\le s_2$.
\end{enumerate}
Suppose that the four errors of $(U,V,A,B)$ are at most $C$, that $h\ge0$, $r>0$, $s_1>0$,
$s_2>0$ and $s\ge1$, that
$\card{\{U(\omega):\omega\in\Omega,\ V(\omega)=v,\ \mu(\omega)>0\}}\le K$ for every $v\in S_2$, and
that
\[
h+K\,se^{-s}+s\Bigl(\beta+\frac{4(C+2)}r+\frac{\CEnt UV+\CEnt VU-\Delta+1}{s_1}
+\frac{\CEnt VU}{s_2}\Bigr)\le\Delta .
\]
Then $\beta\le\Pr[(U,V,A,B)\text{ is jointly typical with parameters }(h,r,s_1,s_2)]$.
\end{proposition}

\begin{proof}
Let $\mathcal T$ be the event that $(U,V,A,B)$ is jointly typical. On an atom of positive mass
the first condition of (i) holds, so $\mathcal T$ fails there only if $h\le P(U,V,A,B)$ fails or
one of the ten inequalities $x_j\le r_j$ of (ii) and (iii) fails; hence
$\ind{h\le P(U,V,A,B)}-\sum_j\ind{r_j<x_j}\le\ind{\mathcal T}$ there, and taking means,
$\Pr[\mathcal T]\ge\Pr[h\le P(U,V,A,B)]-\Phi$ with $\Phi=\sum_j\Pr[r_j<x_j]$.

We bound $\Phi$. The densities in (ii) have means $e_2=\CMI VAU$, $e_1=\CMI UAV$, $e_4=\CMI VBU$
and $e_3=\CMI UBV$, all at most $C$, so by \cref{lem:tails}(b) the four upper bounds of (ii) fail
with probability at most $(C+1)/r$ each and the four lower bounds with probability at most $1/r$
each. By \cref{lem:joint-density}, $\E[\pos W]=\E[W]+\E[\pos{-W}]\le\CEnt UV+\CEnt VU-\Delta+1$,
and $\E[\pos{S_{V\mid U}(V,U)}]=\CEnt VU$ by \cref{lem:tails}(a). The Markov bound at the end of
the proof of \cref{lem:tails}(b) now gives
\[
\Phi\le\frac{4(C+2)}r+\frac{\CEnt UV+\CEnt VU-\Delta+1}{s_1}+\frac{\CEnt VU}{s_2}.
\]
By \cref{prop:posterior}(b), $e_1,e_3\ge0$ (\cref{lem:logbounds}(g)) and \cref{lem:support}(c),
$\Delta\le\E[P(U,V,A,B)]\le h+s\Pr[h\le P(U,V,A,B)]+K\,se^{-s}$. With the hypothesis this gives
$s(\beta+\Phi)\le s\Pr[h\le P(U,V,A,B)]$, and dividing by $s>0$,
$\Pr[\mathcal T]\ge\Pr[h\le P(U,V,A,B)]-\Phi\ge\beta$.
\end{proof}

\section{Posterior isolation and general-law extraction}\label{sec:selection}

This section turns positive mass of jointly typical quadruples (\cref{prop:joint-typical}) into
an induced matching decomposition and proves \cref{thm:general}. \Cref{sec:selection-overlap}
concerns weighted arrays only: a family of arrays $\theta_u$, indexed by candidate colours $u$
with weights $w(u)$, yields induced matchings once candidates of comparable level are dominated,
on every cell where both of them pass two endpoint tests, by a weight $\sigma$ of total mass at
most one. The colours of the graph are the positions of a random list of candidates, and the cells
of a position are those that no other position claims; \cref{prop:sampling} is applied at the end.
In \cref{sec:selection-slice} the arrays are the conditional laws of $(A,B)$ given $U=u$ and a
fixed value $V=v$, the weight $\sigma$ is the posterior $\sigma_{ab}$ of \cref{def:posterior},
which is nonnegative by \cref{prop:posterior}(a), and the domination is derived from the defining
inequalities of a jointly typical quadruple. \Cref{sec:general} chooses the parameters.

\subsection{Level sets and isolated mass}\label{sec:selection-overlap}

\begin{proposition}[Selection by overlap]\label{prop:overlap}\label{def:isolated}
Let $S_1$ be a set and $S_3,S_4$ finite sets, let $\theta\colon S_1\times S_3\times S_4\to\R$,
written $(u,a,b)\mapsto\theta_u(a,b)$, let $\Gamma\subseteq S_1\times S_3\times S_4$ be a relation,
written $\Gamma(u,a,b)$, and let $L_A\subseteq S_3\times S_1$ and $L_B\subseteq S_4\times S_1$ be
relations, the two \emph{endpoint tests}. The \emph{restricted mass} of $u\in S_1$ and the
\emph{overlap} of $u,u'\in S_1$ are
\[
g(u)=\sum_{a\in S_3}\sum_{b\in S_4}\theta_u(a,b)\ind{\Gamma(u,a,b)},\qquad
O(u,u')=\sum_{a\in S_3}\sum_{b\in S_4}\theta_u(a,b)\ind{\Gamma(u,a,b)}\,
\ind{L_A(a,u')\text{ and }L_B(b,u')}.
\]
For $m\in\N$, a list $x=(x_k)_{k\in\nset m}\in S_1^{\nset m}$, $k\in\nset m$, $a\in S_3$ and
$b\in S_4$, the \emph{isolated weight} $z_k(x;a,b)$ is $\theta_{x_k}(a,b)$ if $\Gamma(x_k,a,b)$
holds and there is no $k'\in\nset m$ with $k'\ne k$ such that both $L_A(a,x_{k'})$ and
$L_B(b,x_{k'})$ hold, and $z_k(x;a,b)=0$ otherwise. The \emph{isolated mass} of position $k$ is
$Z_k(x)=\sum_{a\in S_3}\sum_{b\in S_4}z_k(x;a,b)$. Suppose $\theta_u(a,b)\ge0$ for all $u,a,b$.
\begin{enumerate}[label=(\alph*)]
\item For every $m\in\N$, $x\in S_1^{\nset m}$ and $k\in\nset m$,
\[
g(x_k)-\sum_{k'\in\nset m,\ k'\ne k}O(x_k,x_{k'})\le Z_k(x).
\]
\item Suppose that $S_1$ is finite. Let $w\colon S_1\to\R$ with $w\ge0$ and
$\sum_uw(u)\le1$, and suppose $\sum_{a,b}\theta_u(a,b)\le1$ for every $u\in S_1$. Let
$\pi\colon S_3\to\R$ and $\nu\colon S_4\to\R$ be nonnegative with
$\sum_a\pi(a)=\sum_b\nu(b)=1$, let $\ell\colon S_1\to\R$, and let
$\sigma\colon S_3\times S_4\times S_1\to\R$, written $\sigma_{ab}(u)$, satisfy $\sigma\ge0$ and
$\sum_{u\in S_1}\sigma_{ab}(u)\le1$ for all $a,b$. Let $B,K,D,t,\beta\in\R$ and $n,m\in\N$ with
$K\ge1$, $D\ge0$, $t>0$, $\beta>0$, $n>0$ and $m>0$. Suppose that for all $u\in S_1$, $a\in S_3$
and $b\in S_4$ with $\Gamma(u,a,b)$:
\begin{enumerate}[label=(\roman*)]
\item $L_A(a,u)$ and $L_B(b,u)$;
\item $\sum_{b'}\theta_u(a,b')\le e^B\pi(a)$ and $\sum_{a'}\theta_u(a',b)\le e^B\nu(b)$;
\item $\theta_u(a,b)\le K\pi(a)\nu(b)$;
\item $0\le\ell(u)<nt$;
\item for every $u'\in S_1$ such that $\Gamma(u',a',b')$ for some $a',b'$, if
$\ell(u)<\ell(u')+t$, $L_A(a,u')$ and $L_B(b,u')$, then $w(u')\le D\,\sigma_{ab}(u')$.
\end{enumerate}
Suppose further that
\[
\beta\le\sum_{u\in S_1}w(u)g(u)\qquad\text{and}\qquad
(m-1)\,\frac{2}{\beta/n}\,D\le\frac{\beta/n}4 .
\]
Then, with $\beta'=\beta/n$ and $\fs$ as in \cref{prop:sampling},
\[
\RS{\cl K}\Bigl(\frac{\fs(\beta'/8,B)}2\cdot\frac{m\beta'}8,\ \frac{\fs(\beta'/8,B)}2\,\cl K\Bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Fix $a,b$ and put $r=\theta_{x_k}(a,b)\ge0$. If $\Gamma(x_k,a,b)$ fails, the contributions of
$(a,b)$ to both sides vanish. If it holds and no $k'\ne k$ passes both tests at $(a,b)$, both
contributions equal $r$. Otherwise the subtracted sum contains the term $r$ and its terms are
nonnegative, so the left contribution is at most $0=z_k(x;a,b)$. Summing over $a,b$ and
interchanging the sums over $k'$ and over $(a,b)$ gives (a).

(b) Put $\beta'=\beta/n$. Since $\theta\ge0$ and $\sum_{a,b}\theta_u(a,b)\le1$, $0\le g\le1$; if
$g(u)>0$, then $\Gamma(u,a,b)$ for some $a,b$, and (iv) gives $0\le\ell(u)<nt$.

Step 1 (a level set). The levels $\fl{\ell(u)/t}\in\{0,\dots,n-1\}$ of the candidates with $g(u)>0$
split $\sum_uw(u)g(u)\ge\beta$ into $n$ parts, so by pigeonhole one level gives a set
$W\subseteq S_1$ with $g>0$ on $W$, $\ell(u)<\ell(u')+t$ for all $u,u'\in W$, and
$\beta'\le\sum_{u\in W}w(u)g(u)$.

Step 2 (the sampling law). Let $S=\{u\in W:g(u)\ge\beta'/2\}$ and $M=\sum_{u\in S}w(u)$. Since
$w\ge0$, $g\le1$ and $\sum_uw(u)\le1$, we get $\beta'\le M+\beta'/2$, so $M\ge\beta'/2>0$. Let
$\xi=w/M$ on $S$ and $\xi=0$ elsewhere; then $\xi$ is a law on $S_1$ with
$\beta'/2\le\sum_u\xi(u)g(u)\le1$.

Step 3 (competitors). Let $u\in S$ and $\Gamma(u,a,b)$. Every $u'$ with $\xi(u')>0$ lies in
$S\subseteq W$, so $g(u')>0$ gives $\Gamma(u',a',b')$ for some $a',b'$, and $\ell(u)<\ell(u')+t$;
if $u'$ passes both tests at $(a,b)$, (v) gives $\xi(u')\le D\sigma_{ab}(u')/M$. Since $D\ge0$
and $\sum_{u'}\sigma_{ab}(u')\le1$,
\[
c_{ab}:=\sum_{u'\in S_1}\xi(u')\ind{L_A(a,u')\text{ and }L_B(b,u')}\le\frac DM\le\frac{2D}{\beta'} .
\]

Step 4 (mean isolated mass). Let $\E$ denote the mean $\sum_x\xi^{\otimes m}(x)(\,\cdot\,)$ over
lists $x\in S_1^{\nset m}$ of $m$ independent draws from $\xi$. For $k\ne k'$, conditioning on
$x_k$ and using \eqref{eq:product-weights},
\[
\E\,O(x_k,x_{k'})=\sum_u\xi(u)\sum_{a,b}\theta_u(a,b)\ind{\Gamma(u,a,b)}\,c_{ab}
\le\frac{2D}{\beta'}\sum_u\xi(u)g(u)\le\frac{2D}{\beta'},
\]
since a term with $\xi(u)\theta_u(a,b)\ind{\Gamma(u,a,b)}\ne0$ has $u\in S$. By (a) and
\eqref{eq:product-weights}, and by the hypothesis on $m$,
$\E Z_k\ge\sum_u\xi(u)g(u)-(m-1)\,2D/\beta'\ge\beta'/2-\beta'/4=\beta'/4$ for every $k$.

Step 5 (a good list). Since $0\le z_k(x;a,b)\le\theta_{x_k}(a,b)$, we have $0\le Z_k(x)\le1$. Let
$F(x)$ be the number of positions $k$ with $Z_k(x)\ge\beta'/8$; then
$\sum_kZ_k(x)\le F(x)+m\beta'/8$, and summing the last bound over $k$ gives
$\E F\ge m\beta'/4-m\beta'/8=m\beta'/8$. The finite set $S_1^{\nset m}$ is not empty, since $S$ is not empty; a list $x$
maximising $F$ has $F(x)\ge\E F\ge m\beta'/8$, since $\xi^{\otimes m}\ge0$ has total mass $1$
\eqref{eq:product-weights}.

Step 6 (sampling). Let $\Lambda=\{k:Z_k(x)\ge\beta'/8\}$, so $\card\Lambda=F(x)$. Apply
\cref{prop:sampling} to $S_3,S_4,\Lambda$, the laws $\pi,\nu$, the relations
$\Phi(a,k)\colon L_A(a,x_k)$ and $\Psi(b,k)\colon L_B(b,x_k)$, the numbers $\beta'/8>0$, $C=B$ and
$K\ge1$, and the nonnegative arrays $q_k(a,b)=z_k(x;a,b)$, $k\in\Lambda$, whose total masses
$Z_k(x)$ are at least $\beta'/8$. A row of $q_k$ is zero unless $\Gamma(x_k,a,b_0)$ for some $b_0$,
and then $\sum_bq_k(a,b)\le\sum_b\theta_{x_k}(a,b)\le e^B\pi(a)$ by (ii); columns are the same. If
$q_k(a,b)\ne0$, then $\Gamma(x_k,a,b)$ holds, so $q_k(a,b)\le K\pi(a)\nu(b)$ by (iii), both tests
of position $k$ pass at $(a,b)$ by (i), and no other position passes both, also when the list has
repeated entries, since the condition concerns positions. \Cref{prop:sampling} gives
$\RS{\cl K}\bigl(\frac{\fs(\beta'/8,B)}2\card\Lambda,\frac{\fs(\beta'/8,B)}2\cl K\bigr)$; since
$\card\Lambda\ge m\beta'/8$, $\fs\ge0$, and $\RS N(\kappa,s)$ implies $\RS N(\kappa',s)$ for
$\kappa'\le\kappa$ (\cref{def:rs}), the claim follows.
\end{proof}

\subsection{Conditioning on a value of the second variable}\label{sec:selection-slice}

Throughout this subsection $\Omega$ is a finite set, $\mu\colon\Omega\to\R$, and masses are taken
under $\mu$. We use the densities, the quantities $Q$, $\sigma_{ab}$, $P$ and the joint log ratio
$W$ of \cref{def:densities}, and the jointly typical quadruples of \cref{prop:joint-typical}; a
quadruple jointly typical with parameters $(h,r,s_1,s_2)$ is called good. The mass of a predicate
$\Gamma$ on $S_1\times S_2\times S_3\times S_4$ is
$\sum_{\omega}\mu(\omega)\ind{\Gamma(U(\omega),V(\omega),A(\omega),B(\omega))}$. Permuting the
entries of a tuple preserves its mass. When $\mu\ge0$, the mass of a tuple is at most the mass of
any projection of that tuple, by \cref{lem:fibres}(b). Both facts are used without further
mention.

\begin{lemma}\label{lem:slice}
\begin{enumerate}[label=(\alph*)]
\item Let $\mu$ be a law, let $U,V,A,B$ be maps from $\Omega$ into finite sets $S_1,S_2,S_3,S_4$,
let $\Gamma$ be a predicate on $S_1\times S_2\times S_3\times S_4$ and $\beta\in\R$ with
$\beta\le\sum_\omega\mu(\omega)\ind{\Gamma(U(\omega),V(\omega),A(\omega),B(\omega))}$. Then there is
$v\in S_2$ with $p_V(v)>0$ and
\[
\beta\le\sum_{u\in S_1}\frac{p_{U,V}(u,v)}{p_V(v)}\sum_{a\in S_3}\sum_{b\in S_4}
\ind{\Gamma(u,v,a,b)}\,\frac{p_{U,V,A,B}(u,v,a,b)}{p_{U,V}(u,v)} .
\]
\item Let $\mu\ge0$, let $U\colon\Omega\to S_1$, $V\colon\Omega\to S_2$ and $X\colon\Omega\to T$ be
maps into sets, let $u\in S_1$, $v\in S_2$, $x\in T$ with $p_{U,X,V}(u,x,v)>0$, and let $r\in\R$
with $\abs{i_{V;X\mid U}(v,x,u)}\le r$ and $\abs{i_{U;X\mid V}(u,x,v)}\le r$. Then
\[
e^{-2r}\frac{p_{X,V}(x,v)}{p_V(v)}\le\frac{p_{X,U}(x,u)}{p_U(u)}\le e^{2r}\frac{p_{X,V}(x,v)}{p_V(v)},
\qquad
\frac{p_{U,X,V}(u,x,v)}{p_{U,V}(u,v)}\le e^{r}\frac{p_{X,V}(x,v)}{p_V(v)} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $F(v)$ be the right side, the conditional probability of $\Gamma$ given $V=v$. For all
$u,v,a,b$ the product $p_V(v)\cdot(p_{U,V}(u,v)/p_V(v))\cdot(p_{U,V,A,B}(u,v,a,b)/p_{U,V}(u,v))$
equals $p_{U,V,A,B}(u,v,a,b)$: the quotients cancel when the masses are positive, and both sides
vanish otherwise, since $0\le p_{U,V,A,B}(u,v,a,b)\le p_{U,V}(u,v)\le p_V(v)$. Grouping the
$\omega$ by the value of $(U,V,A,B)$ (\cref{lem:fibres}(a), (c)), the mass of $\Gamma$ is therefore
$\sum_vp_V(v)F(v)$. If $F(v)<\beta$ for every $v$ with $p_V(v)>0$, then, as such $v$ exist and
$\sum_vp_V(v)=1$, this sum is less than $\beta$, contrary to the hypothesis.

(b) All masses involved are at least $p_{U,X,V}(u,x,v)>0$, so the logarithms split, and
\[
i_{V;X\mid U}(v,x,u)=\log\frac{p_{U,X,V}(u,x,v)}{p_{U,V}(u,v)}-\log\frac{p_{X,U}(x,u)}{p_U(u)},\qquad
i_{U;X\mid V}(u,x,v)=\log\frac{p_{U,X,V}(u,x,v)}{p_{U,V}(u,v)}-\log\frac{p_{X,V}(x,v)}{p_V(v)}:
\]
each density compares the conditional probability of $X=x$ given $(U,V)=(u,v)$ with that given
$U=u$, respectively $V=v$. Their difference is
$\log(p_{X,U}(x,u)/p_U(u))-\log(p_{X,V}(x,v)/p_V(v))\in[-2r,2r]$, and $i_{U;X\mid V}(u,x,v)\le r$
is the logarithm of the third inequality. Exponentiating gives the claims.
\end{proof}

The next proposition fixes a value $v$ of $V$ and applies \cref{prop:overlap}(b) to the candidates
$u$, weighted by their conditional probability given $V=v$. Two candidates $u,u'$ compete at a
cell $(a,b)$ when both pass the endpoint tests there; if $(u,v,a,b)$ is good and $u'$ competes
with $u$ at $(a,b)$, the tests at $u'$ and \cref{lem:slice}(b) at $u$ make the conditional
probabilities of $a$ and of $b$ given $u'$ at least $e^{-4r}$ times those given $u$.
The level $\ell(u)=S_{V\mid U}(v,u)$ measures how unlikely $v$ is given $u$. The posterior log ratio
of a good quadruple $(u,v,a,b)$ is at least $h$, and it is the sum of $\ell(u)$, the logarithms of
the conditional probabilities of $a$ and of $b$ given $u$, and terms that depend only on
$(v,a,b)$: if $S_1$ is finite and $\mu\ge0$, then for every $\omega$ with $\mu(\omega)>0$ and
$(u,v,a,b)=(U(\omega),V(\omega),A(\omega),B(\omega))$
\[
P(u,v,a,b)=-\log\frac{p_{U,V}(u,v)}{p_U(u)}+\log\frac{p_{A,U}(a,u)}{p_U(u)}
+\log\frac{p_{B,U}(b,u)}{p_U(u)}+\log p_V(v)-\log Q(a,b)
=\log\frac{\sigma_{ab}(u)}{p_{U,V}(u,v)/p_V(v)} .
\]
For a competitor $u'$ of comparable level the same sum at $u'$ therefore loses at most
$t+8r$, and this bounds the weight of $u'$ by $e^{-h+t+8r}$ times its posterior weight
$\sigma_{ab}(u')$, which is the domination required by \cref{prop:overlap}(b)(v).

\begin{proposition}[From good mass to a graph]\label{prop:good-mass}
Let $\mu$ be a law on $\Omega$, let $U,V,A,B$ be maps from $\Omega$ into finite sets
$S_1,S_2,S_3,S_4$, let $h,r,s_1,s_2,t,\beta\in\R$ and $n,m\in\N$ with $s_1\ge0$, $t>0$, $\beta>0$,
$n>0$, $m>0$ and $s_2<nt$. Suppose that the mass of the quadruples jointly typical with parameters
$(h,r,s_1,s_2)$ (\cref{prop:joint-typical}) is at least $\beta$, and that
\[
(m-1)\,\frac{2}{\beta/n}\,e^{-h+t+8r}\le\frac{\beta/n}4 .
\]
Then, with $\beta'=\beta/n$ and $\fs$ as in \cref{prop:sampling},
\[
\RS{\cl{e^{s_1}}}\Bigl(\frac{\fs(\beta'/8,r)}2\cdot\frac{m\beta'}8,\ \frac{\fs(\beta'/8,r)}2\,\cl{e^{s_1}}\Bigr).
\]
\end{proposition}

\begin{proof}
By \cref{lem:slice}(a) for the good predicate there is $v\in S_2$ with $p_V(v)>0$ such that the
slice sum of good quadruples at $v$ is at least $\beta$. We write $p(\cdot)$ for masses, the
variables being read off from the letters ($p(a,u)=p_{A,U}(a,u)$, $p(u,a,v)=p_{U,A,V}(u,a,v)$ and
so on), and $v$ stays fixed. We apply \cref{prop:overlap}(b) to $S_1,S_3,S_4$ and
\[
w(u)=\frac{p(u,v)}{p(v)},\quad \theta_u(a,b)=\frac{p(u,v,a,b)}{p(u,v)},\quad
\pi(a)=\frac{p(a,v)}{p(v)},\quad \nu(b)=\frac{p(b,v)}{p(v)},
\]
the relation $\Gamma(u,a,b)$ that $(u,v,a,b)$ is good, the tests
\[
L_A(a,u):\ e^{-2r}\pi(a)\le\frac{p(a,u)}{p(u)},\qquad
L_B(b,u):\ e^{-2r}\nu(b)\le\frac{p(b,u)}{p(u)},
\]
the level $\ell(u)=S_{V\mid U}(v,u)$, the posterior $\sigma_{ab}(u)$, the number $r$ in place of the
parameter $B$ of \cref{prop:overlap}(b), the numbers $K=e^{s_1}$, $D=e^{-h+t+8r}$ and $t,\beta,n,m$. Then $\sum_uw(u)g(u)$ is the slice sum at $v$, so
it is at least $\beta$, the hypothesis on $m$ is the assumed inequality, and the conclusion of
\cref{prop:overlap}(b) is the claim. It remains to verify its hypotheses.

The sums. All functions are nonnegative (\cref{prop:posterior}(a) for $\sigma$). Summing the
masses $p(u,v)$, $p(a,v)$ and $p(b,v)$ over $u$, $a$ and $b$ gives $p(v)>0$, so $\sum_uw(u)=1$ and
$\pi,\nu$ are laws. Summing $p(u,v,a,b)$ over $a,b$ gives $p(u,v)$, so
$\sum_{a,b}\theta_u(a,b)=p(u,v)/p(u,v)\le1$. Likewise $\sum_u\sigma_{ab}(u)=Q(a,b)/Q(a,b)\le1$.
Since $s_1\ge0$, we have $K=e^{s_1}\ge1$, and $D=e^{-h+t+8r}>0$.

In (i) to (iv) let $(u,v,a,b)$ be good. Then $p(u,a,v)\ge p(u,v,a,b)>0$ and $p(u,b,v)>0$, so
\cref{lem:slice}(b) applies with $X=A$ at $(u,a,v)$ and with $X=B$ at $(u,b,v)$.

(i) The first inequalities of \cref{lem:slice}(b) are $L_A(a,u)$ and $L_B(b,u)$.

(ii) Summing $p(u,v,a,b')$ over $b'$ gives $p(u,a,v)$, so
$\sum_{b'}\theta_u(a,b')=p(u,a,v)/p(u,v)\le e^r\pi(a)$ by the third inequality of
\cref{lem:slice}(b); the column bound is the same with $X=B$.

(iii) All masses in $W(u,v,a,b)$ are positive, so $W\le s_1$ reads
$\log\theta_u(a,b)\le s_1+\log\pi(a)+\log\nu(b)$, and exponentiating gives
$\theta_u(a,b)\le e^{s_1}\pi(a)\nu(b)$.

(iv) $\ell(u)\ge0$ by \cref{lem:tails}(a), and $\ell(u)\le s_2<nt$ by goodness.

(v) Let $(u,v,a,b)$ be good, let $u'\in S_1$ be such that $(u',v,a',b')$ is good for some
$a',b'$, and suppose $\ell(u)<\ell(u')+t$, $L_A(a,u')$ and $L_B(b,u')$. Goodness of $(u,v,a,b)$
makes $p(u)$, $p(u,v)$, $p(a,u)$, $p(b,u)$, $p(a,v)$ and $p(b,v)$ positive, and goodness of
$(u',v,a',b')$ makes $p(u')$ and $p(u',v)$ positive. Moreover $Q(a,b)\ge p(a,u)p(b,u)/p(u)>0$
(\cref{prop:posterior}(a)). The test $L_A(a,u')$ gives $p(a,u')/p(u')\ge e^{-2r}\pi(a)>0$, hence
$p(a,u')>0$, and likewise $p(b,u')>0$. For $z\in\{u,u'\}$ put
\[
E(z)=\ell(z)+\log\frac{p(a,z)}{p(z)}+\log\frac{p(b,z)}{p(z)}+\log p(v)-\log Q(a,b),
\qquad \ell(z)=\log p(z)-\log p(z,v),
\]
where the formula for $\ell(z)$ uses $p_{V,U}(v,z)=p_{U,V}(z,v)$. Expanding the logarithms,
\[
E(z)=\log\frac{\sigma_{ab}(z)}{p(z,v)/p(v)}=\log\frac{\sigma_{ab}(z)}{w(z)},
\]
and $E(u)=P(u,v,a,b)\ge h$. By the second inequality of \cref{lem:slice}(b) at $u$ and the test
$L_A(a,u')$,
\[
\log\frac{p(a,u')}{p(u')}\ge-2r+\log\pi(a)\ge-4r+\log\frac{p(a,u)}{p(u)},
\]
and in the same way $\log\bigl(p(b,u')/p(u')\bigr)\ge-4r+\log\bigl(p(b,u)/p(u)\bigr)$. Together
with $\ell(u')>\ell(u)-t$ this gives $E(u')\ge E(u)-t-8r\ge h-t-8r$, that is,
$\log w(u')\le-h+t+8r+\log\sigma_{ab}(u')$, and exponentiating gives
$w(u')\le D\sigma_{ab}(u')$. No goodness of a quadruple with the entries $u',a,b$ is used.
\end{proof}

\subsection{Linear deficits of general laws}\label{sec:general}

This subsection proves \cref{thm:general}. \Cref{prop:finite-alphabets} treats tuples with finite
value sets: it applies \cref{prop:joint-typical} and \cref{prop:good-mass} with $h,s,s_1,s_2,t$
proportional to $R$ and a fixed information-density cutoff $r$, and checks the two numerical
conditions. The proof of \cref{thm:general} at the end removes the finiteness of the value sets by
passing to images.

\begin{proposition}[Finite value sets]\label{prop:finite-alphabets}
Let $C,c\in\R$ with $C>0$ and $c>0$. There are $\alpha,\gamma,b,R_0\in\R$ with $\alpha>0$,
\[
\gamma=\frac{c^2}{512(C+1)(2C+1)},\qquad b=\frac{16(C+1)(2C+1)}c ,
\]
such that the following holds for every $R\in\R$ with $R\ge R_0$. Let $\Omega$ be a finite set,
$\mu\colon\Omega\to\R$, and let $U,V,A,B$ be maps from $\Omega$ into finite sets
$S_1,S_2,S_3,S_4$ such that $\mu$ is a law, the errors of $(U,V,A,B)$ are at most $C$,
$cR\le\Delta(U,V,A,B)$, $\CEnt VU\le CR$, and
$\card{\{U(\omega):\omega\in\Omega,\ V(\omega)=v,\ \mu(\omega)>0\}}\le e^{CR}$ for every $v\in S_2$.
Then there is $N\in\N$ with $N=\cl{e^{bR}}$, $bR\le\log N\le bR+1$ and $\RS N(N^\gamma,\alpha N)$.
\end{proposition}

\begin{proof}
Constants. Put $C'=C+1$, $\rho=c/4$, $g=c/(2C')$,
\[
B_0=\frac{16(C+2)}g,\quad B_1=\frac{8(2C+1)}g,\quad B_2=\frac{8C}g,\quad
n=\Bigl\lfloor\frac{2B_2}\rho\Bigr\rfloor+1,\quad \beta'=\frac{g/2}n,\quad
f_0=\fs(\beta'/8,B_0),
\]
with $\fs$ as in \cref{prop:sampling}, and $\alpha=f_0/2$, $\gamma=\rho/(8B_1)$, $b=B_1$. All of
these are positive, and substituting $g$ gives the stated values of $b$ and $\gamma$. Choose
$R_0\ge1$ such that every $R\ge R_0$ satisfies
\[
\text{(R1) } e^{-R}\le\frac c{4C'},\qquad
\text{(R2) } e^{8B_0-\rho R/4}\le\frac{\beta'^2}8,\qquad
\text{(R3) } \gamma\le\frac{\rho R}8+\log\frac{f_0\beta'}{32};
\]
this is possible since the left sides of (R1) and (R2) decrease to $0$ and the right side of
(R3) increases without bound as $R$ grows.

Let $R\ge R_0$ and let $\Omega,\mu,U,V,A,B$ be as in the statement. Then $R\ge1$ and $cR\ge0$, and
\cref{lem:support}(a) with $K=e^{CR}$ gives $\CEnt UV\le CR$.

The good mass. We apply \cref{prop:joint-typical} with $h=\rho R$, $r=B_0$, $s_1=B_1R$,
$s_2=B_2R$, $K=e^{CR}$, $s=C'R\ge1$ and the mass bound $g/2$. By (R1),
$Kse^{-s}=C'Re^{-R}\le cR/4$. Next, $4(C+2)/B_0=g/4$; since
$\CEnt UV+\CEnt VU-\Delta+1\le2CR-cR+1\le(2C+1)R$, the third term of the bracket is at most
$(2C+1)/B_1=g/8$; and $\CEnt VU/(B_2R)\le C/B_2=g/8$. Hence the bracket is at most
$g/2+g/4+g/8+g/8=g$, and $s$ times it is at most $C'Rg=cR/2$. Adding $h=cR/4$ and the tail term,
the left side of the condition is at most $cR\le\Delta$. Therefore the mass of the quadruples
jointly typical with parameters $(\rho R,B_0,B_1R,B_2R)$ is at least $g/2$.

The graph. Put $t=\rho R/2>0$ and $m=\fl{e^{\rho R/4}}\ge1$. As $n>2B_2/\rho$, we have
$s_2=B_2R=(2B_2/\rho)\,t<nt$. With $m-1\le e^{\rho R/4}$ and (R2),
\[
(m-1)\frac2{\beta'}e^{-\rho R+\rho R/2+8B_0}\le\frac2{\beta'}e^{8B_0-\rho R/4}\le\frac{\beta'}4 .
\]
\Cref{prop:good-mass} with these parameters, the mass bound $g/2$, $n$ and $m$ gives, for
$N=\cl{e^{B_1R}}$,
\[
\RS N\Bigl(\frac{f_0}2\cdot\frac{m\beta'}8,\ \frac{f_0}2N\Bigr).
\]
Since $e^{B_1R}\le N<e^{B_1R}+1\le2e^{B_1R}\le e^{B_1R+1}$, we have $bR\le\log N\le bR+1$, hence
$N^\gamma\le e^{\gamma B_1R+\gamma}=e^{\rho R/8+\gamma}$. By (R3), and by $m\ge e^{\rho R/4}/2$
(for $x\ge1$, $2\fl x\ge\fl x+1>x$),
\[
N^\gamma\le\frac{f_0\beta'}{32}e^{\rho R/4}\le\frac{f_0\beta'}{16}\,m=\frac{f_0}2\cdot\frac{m\beta'}8 .
\]
Since $\RS N(\kappa,s)$ implies $\RS N(\kappa',s)$ for $\kappa'\le\kappa$, we obtain
$\RS N(N^\gamma,\alpha N)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:general}]
Let $\alpha,\gamma,b,R_0$ be given by \cref{prop:finite-alphabets} for $C$ and $c$; they are
chosen before $R$ and before any witness of $\Dlaw(C,c,R)$, and $b$ and $\gamma$ are those of
\cref{thm:general}. Let $R\ge R_0$, and let $\Omega,\mu,S_1,S_2,S_3,S_4,U,V,A,B$ witness
$\Dlaw(C,c,R)$. We first restrict to finite value sets. Let $\hat U,\hat V,\hat A,\hat B$ be the
image factorisations of \cref{lem:fibres}(h), with values in the finite sets $U(\Omega)$,
$V(\Omega)$, $A(\Omega)$ and $B(\Omega)$; they induce the same equality relations on $\Omega$ as
$U,V,A,B$. Hence \cref{lem:fibres}(g) shows that the errors of $(\hat U,\hat V,\hat A,\hat B)$ are
at most $C$, that $\Delta(\hat U,\hat V,\hat A,\hat B)=\Delta(U,V,A,B)\ge cR$ and that
$\CEnt{\hat V}{\hat U}=\CEnt VU\le CR$, and the second part of \cref{lem:fibres}(h) gives
$\card{\{\hat U(\omega):\hat V(\omega)=v,\ \mu(\omega)>0\}}\le e^{CR}$ for every $v\in V(\Omega)$.
\Cref{prop:finite-alphabets} applied to $\mu$ and $\hat U,\hat V,\hat A,\hat B$ gives
$\RS N(N^\gamma,\alpha N)$ for $N=\cl{e^{bR}}$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Do there exist $\alpha,\delta>0$ and $N_0\in\N$ such that $\RSd N\delta(\alpha)$ holds for every
$N\ge N_0$? By \cref{thm:equivalence} this is equivalent to each of the conditions on palette
parity laws stated there.
\item Let $c>0$, and suppose that for every sufficiently small $\varepsilon>0$ there are finite random
variables $U,V,A,B$ with $J>0$, $e_1,e_2,e_3,e_4\le\varepsilon J$ and
$\Delta\ge c\varepsilon\log(1/\varepsilon)J$, with no further structure. Do there exist
$\alpha,\delta>0$ and $N_0\in\N$ such that $\RSd N\delta(\alpha)$ holds for every $N\ge N_0$?
\item Let $C,c>0$. In \cref{def:general} replace the bound on the number of values of $U$ with
$V=v$ by $\CEnt UV\le CR$. Are there $\alpha,\gamma>0$ and $R_0\in\R$ such that for every $R\ge R_0$
every law satisfying the modified conditions gives $\RS N(N^\gamma,\alpha N)$ with
$N=\cl{e^{bR}}$, $b=16(C+1)(2C+1)/c$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:equivalence,thm:extraction,thm:general} they are the statement, defined
as a proposition, and its proof in batch \texttt{B0154} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, the public verification name of that proof in the same batch, and the
restatement in the Lake project \texttt{papers/P0050/lean} of \cite{li2026math}. For the numbered
statements whose rows name a file \texttt{P0050/\dots} they are declarations of that Lake project,
which requires Mathlib and batch \texttt{B0154}, possibly together with declarations of the batch;
for all other numbered statements they are declarations of batch \texttt{B0154}.

A path such as \texttt{B0154/Statements/Main.lean} denotes the file
\path{batches/B0154/B0154/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0154}, and the names in it are relative to the namespace \texttt{B0154}. A path such as
\texttt{P0050/Theorems.lean} denotes the file \path{papers/P0050/lean/P0050/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0050}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:equivalence}] \path{SharpDeficitEquivalence}, \path{sharp_deficit_equivalence}, \path{R0375}, \path{thm_equivalence}, in \path{B0154/Statements/Main.lean}, \path{B0154/Parity/Equivalence.lean}, \path{B0154/Verify.lean}, \path{P0050/Theorems.lean}
\item[\cref{thm:extraction}] \path{SharpDeficitForcesInducedMatchings}, \path{sharp_deficit_forces_induced_matchings}, \path{R0374}, \path{thm_extraction}, in \path{B0154/Statements/Main.lean}, \path{B0154/Parity/Main.lean}, \path{B0154/Verify.lean}, \path{P0050/Theorems.lean}
\item[\cref{thm:general}] \path{LinearDeficitForcesInducedMatchings}, \path{linear_deficit_quantitative}, \path{R0376}, \path{thm_general}, in \path{B0154/Statements/Main.lean}, \path{B0154/General/LinearDeficit.lean}, \path{B0154/Verify.lean}, \path{P0050/Theorems.lean}
\item[\cref{lem:fibres}] \path{supportImage}, \path{law_pos_of_mem}, \path{law_eq_zero_of_notMem}, \path{law_le_law}, \path{law_le_one}, \path{sum_mul_comp}, \path{sum_mul_div_law}, \path{sum_law}, \path{entropy_eq}, \path{sum_law_pair}, \path{entropy_congr}, \path{mutualInfo_congr}, \path{imageFactorization}, \path{imageFactorization_eq_iff}, \path{condEntropy_congr}, \path{condMutualInfo_congr}, \path{ingletonDeficit_congr}, \path{errorTermsLE_congr}, \path{card_image_imageFactorization_le}, in \path{B0154/Info/Basic.lean}, \path{B0154/Parity/Forward.lean}, \path{B0154/General/Reduction.lean}
\item[\cref{lem:logbounds}] \path{sum_mul_log_le}, \path{sum_mul_log_le_log}, \path{entropy_nonneg}, \path{entropy_le_log_card}, \path{condEntropy_nonneg}, \path{mutualInfo_eq}, \path{condMutualInfo_eq}, \path{sum_mul_log_div_nonneg}, \path{mutualInfo_nonneg}, \path{condMutualInfo_nonneg}, \path{sum_mul_div_law_pair_le}, \path{sum_mul_max_log_div_le}, in \path{B0154/Info/Basic.lean}, \path{B0154/Info/Tails.lean}, \path{B0154/Parity/Typical.lean}
\item[\cref{def:restrict}] \path{restrictParity}, in \path{B0154/Statements/Main.lean}
\item[\cref{def:palette}] \path{PaletteParityLaw}, in \path{B0154/Statements/Main.lean}
\item[\cref{def:partition}] \path{IsInducedMatchingDecomposition}, \path{HasInducedMatchings}, \path{IsInducedMatchingPartition}, \path{RuzsaSzemerediGraph}, \path{RuzsaSzemerediGraphAvg}, in \path{B0154/Graph/Basic.lean}, \path{B0154/Statements/Main.lean}
\item[\cref{def:general}] \path{LinearDeficitLaw}, in \path{B0154/Statements/Main.lean}
\item[\cref{prop:palette}] \path{paletteParityLaw_entropies}, \path{addUnitVector}, \path{withParity}, in \path{B0154/Parity/Entropies.lean}
\item[\cref{lem:one-graph}] \path{paletteParityLaw_of_graph}, in \path{B0154/Parity/GraphLaw.lean}
\item[\cref{prop:reverse}] \path{paletteParityLaw_of_graphs}, \path{log_le_half_mul_log_two}, in \path{B0154/Parity/GraphLaw.lean}, \path{B0154/Parity/Parameters.lean}
\item[\cref{cor:decomposition-law}] \path{decompLaw}, \path{decompColour}, \path{decompLeft}, \path{decompRight}, \path{cor_decomposition_law}, \path{PaletteTests}, in \path{P0050/Graphs.lean}, \path{P0050/Palette.lean}
\item[\cref{cor:padding}] \path{padLaw}, \path{cor_padding}, \path{cor_padding_tests}, in \path{P0050/Corollaries.lean}
\item[\cref{prop:repeated-colour}] \path{copyWeight}, \path{splitLaw}, \path{cor_split_witness}, \path{PaletteTests}, in \path{P0050/Copies.lean}, \path{P0050/Palette.lean}
\item[\cref{cor:obstruction}] \path{cor_padding_removal}, in \path{P0050/Palette.lean}
\item[\cref{cor:subsequences}] \path{cor_return_frequent}, \path{FrequentPaletteZero}, \path{FrequentPalette}, \path{FrequentGraphs}, \path{FrequentGraphsAvg}, \path{cor_subsequences}, \path{log_le_half_mul_log_two}, in \path{P0050/Palette.lean}, \path{B0154/Parity/Parameters.lean}
\item[\cref{lem:transport}] \path{HasInducedMatchings.mono}, \path{HasInducedMatchings.map}, \path{HasInducedMatchings.prod}, \path{HasInducedMatchings.pow}, \path{HasInducedMatchings.copies}, in \path{B0154/Graph/Basic.lean}
\item[\cref{lem:averages}] \path{ruzsaSzemerediGraphAvg_of_ruzsaSzemerediGraph}, \path{exists_subset_card_mul_sum_ge}, \path{exists_partition_card_eq}, in \path{B0154/Graph/Average.lean}, \path{B0154/Parity/GraphLaw.lean}
\item[\cref{lem:separation}] \path{IsMatching}, \path{exists_matching_of_sum_le}, \path{hasInducedMatchings_of_separated}, in \path{B0154/Graph/Matching.lean}
\item[\cref{lem:secondmoment}] \path{sum_piWeight_mul_sq_le}, \path{pairExpect_row_sq_le}, in \path{B0154/Sampling/ProductWeights.lean}, \path{B0154/Sampling/InducedMatchings.lean}
\item[\cref{prop:sampling}] \path{hasInducedMatchings_of_sampling}, in \path{B0154/Sampling/InducedMatchings.lean}
\item[\cref{lem:smallprob}] \path{mul_neg_log_le_of_le_exp}, \path{entropy_le_of_atom}, \path{sum_neg_log_le_mutualInfo}, in \path{B0154/Info/Tails.lean}
\item[\cref{lem:largest}] \path{parity_mutualInfo_sum_ge}, \path{parity_parameters}, in \path{B0154/Parity/Parameters.lean}
\item[\cref{lem:typical}] \path{IsTypical}, \path{typical_prob_ge}, in \path{B0154/Parity/Typical.lean}
\item[\cref{prop:colour-entropy}] \path{hasInducedMatchings_of_colour_entropy}, in \path{B0154/Parity/InducedMatchings.lean}
\item[\cref{def:densities}] \path{condInfoDensity}, \path{condSelfInfo}, \path{condIndepLaw}, \path{posteriorLogRatio}, \path{jointLogRatio}, in \path{B0154/General/Density.lean}, \path{B0154/General/Posterior.lean}
\item[\cref{lem:tails}] \path{sum_mul_condInfoDensity}, \path{sum_mul_condSelfInfo}, \path{condSelfInfo_nonneg}, \path{sum_mul_max_neg_condInfoDensity_le}, \path{sum_mul_max_condInfoDensity_le}, \path{sum_mul_ite_condInfoDensity_lt}, \path{sum_mul_ite_neg_condInfoDensity_lt}, in \path{B0154/General/Density.lean}
\item[\cref{prop:posterior}] \path{condIndepLaw_nonneg}, \path{le_condIndepLaw}, \path{condIndepLaw_pos}, \path{posteriorLogRatio_le_condSelfInfo}, \path{sum_condIndepLaw}, \path{sum_mul_log_condIndepLaw_le}, \path{ingletonDeficit_add_le_sum_mul_posteriorLogRatio}, \path{cor_posterior_density_eq}, in \path{B0154/General/Posterior.lean}, \path{P0050/Corollaries.lean}
\item[\cref{lem:joint-density}] \path{sum_mul_jointLogRatio_eq}, \path{sum_mul_jointLogRatio_le}, \path{sum_mul_max_neg_jointLogRatio_le}, \path{cor_joint_density_eq}, in \path{B0154/General/Posterior.lean}, \path{P0050/Corollaries.lean}
\item[\cref{lem:support}] \path{condEntropy_le_log_of_card_le}, \path{sum_mul_tail_condSelfInfo_le}, \path{sum_mul_posteriorLogRatio_le}, in \path{B0154/General/Posterior.lean}
\item[\cref{prop:joint-typical}] \path{IsJointlyTypical}, \path{typical_mass_ge}, in \path{B0154/General/Typical.lean}
\item[\cref{prop:overlap}] \path{restrictedMass}, \path{overlapMass}, \path{isolatedWeight}, \path{isolatedMass}, \path{restrictedMass_sub_le_isolatedMass}, \path{hasInducedMatchings_of_candidates}, in \path{B0154/General/Selection.lean}
\item[\cref{lem:slice}] \path{exists_slice_mass_ge}, \path{cond_ratio_bounds}, in \path{B0154/General/Conditional.lean}
\item[\cref{prop:good-mass}] \path{hasInducedMatchings_of_typical_mass}, in \path{B0154/General/Conditional.lean}
\item[\cref{prop:finite-alphabets}] \path{linear_deficit_finite}, in \path{B0154/General/LinearDeficit.lean}
\end{itemize}
\end{small}

\end{document}